\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem,booktabs,array,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand\ZZ{\mathbb Z}
\newcommand\OO{\mathcal O}
\newcommand\Aff{\mathbb A}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\im}{im}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\newcommand\QQ{\mathbb Q}
\newcommand\CC{\mathbb C}
\newcommand\LL{\mathbb L}
\newcommand\FF{\mathbb F}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Gal}{Gal}
\newcommand{\Scal}{\mathscr S}
\newcommand{\Alg}{\mathscr A}
\newcommand{\Stk}{\mathcal S}
\title{Square-Zero Classes of Infinite Order\\ in the Dimension Completion\\ of the Grothendieck Ring of Varieties}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={Square-Zero Classes of Infinite Order in the Dimension Completion of the Grothendieck Ring of Varieties},pdfdisplaydoctitle=true}
\begin{document}
\maketitle
\begin{abstract}
Over every field of characteristic zero the dimension completion of the Lefschetz-localized Grothendieck ring of varieties contains a square-zero ideal with a free abelian subgroup of rank the cardinality of the continuum. In particular the completed ring remains nonreduced after tensoring with the rationals. We also construct classes over the rational numbers whose pairwise products vanish already in the ring of varieties and whose images in the completion are linearly independent modulo three. The Lefschetz localization and the Grothendieck ring of stacks with affine stabilizers are therefore nonreduced. Our product relation comes from integral permutation lattices for two distinct primes. An additive invariant of integral Hodge structures separates the resulting classes of products of elliptic curves. Varying the imaginary quadratic field gives detected values of unbounded order. Convergent sums turn this unboundedness into infinite additive order, even modulo finite sums of stack classes with Laurent series coefficients. We also construct a single family of completed square-zero classes that remains linearly independent modulo every odd integer greater than one.
\end{abstract}
\clearpage
\tableofcontents

\section{Survival of nilpotents}\label{sec:intro}

A square-zero class can disappear twice on the way from algebraic varieties to motivic integration. A power of the affine line may annihilate it. Even if this never happens, after localization it might admit representatives of arbitrarily negative virtual dimension. There is a further question about coefficients. An additive invariant taking values in a finite group can prove nonvanishing in the integral completion and still say nothing about the same element after tensoring with $\QQ$.

We address all three issues. The first construction is finite and takes place over $\QQ$. A second construction uses a convergent series and yields a different conclusion about the size and additive order of the nilpotent ideal. We distinguish the two because the second conclusion does not follow from counting the examples in the first.

\subsection{The statements}

Let $k$ be a field of characteristic zero. Use the notation
\[
 R_k=K_0(\mathrm{Var}_k),\qquad
 \LL=[\Aff^1_k],\qquad
 M_k=R_k[\LL^{-1}],\qquad
 \widehat M_k=\varprojlim_m M_k/F^mM_k ,
\]
where $F^m$ denotes virtual dimension at most $-m$. The inverse limit is taken on additive groups with the continuous product described below. Write $\Stk_k$ for the Grothendieck ring of algebraic stacks of finite type with affine stabilizers in the sense of Ekedahl \cite{hdEk}. The relevant maps are
\[
             R_k\longrightarrow M_k\longrightarrow
                    \Stk_k\longrightarrow\widehat M_k .
\]
Neither injectivity of the arrows nor separatedness of the dimension filtration will be assumed.

\begin{theorem}[Finite classes]\label{main:finite}
There are classes $x_i,y_i\in R_{\QQ}$, $i\ge1$, with the following properties after extension to every such $k$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Each $x_i$ is a difference of classes of smooth projective threefolds over $\QQ$, allowed to be geometrically disconnected. In $\Stk_k$ all $x_i x_j$ vanish, including the squares.
\item There is a single monic polynomial $P\in\ZZ[t]$ of degree $143$ such that $y_i=P(\LL)x_i$ and
\[
                     x_i y_j=y_i y_j=0\quad\text{in } R_k .
\]
\item In $\widehat M_k/3\widehat M_k$ each of the two families separately is linearly independent over $\FF_3$. The same holds in the reductions modulo three of all three preceding rings.
\end{enumerate}
In particular each of the four integral rings is nonreduced.
\end{theorem}

The threefolds in (a) come from products of three elliptic curves over a number field, with their structure morphisms composed down to $\QQ$. The individual threefolds have the same rational Hodge numbers. The invariant used for (c) distinguishes ideal classes of certain lattices of homomorphisms.

For the next result let
\[
       \Scal=\ZZ((t^{-1})), \qquad
       \Alg_k=\Scal\cdot\im(\Stk_k\longrightarrow\widehat M_k)
                            \ \subseteq\ \widehat M_k ,
\]
where $t$ acts as $\LL$. In this definition we take finite sums of products with scalars. All infinite series within a scalar have exponents bounded above. The group $\Alg_k$ is a subring. The quotient by it below is a quotient of modules.

\begin{theorem}[Infinite order after completion]\label{main:large}
There are elements $Z_\alpha\in\widehat M_{\QQ}$ indexed by the infinite binary sequences such that for every field $k$ of characteristic zero their images satisfy
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Z_\alpha Z_\beta=0$ for all $\alpha,\beta$,
\item their images in $\widehat M_k/\Alg_k$ are linearly independent over $\Scal$.
\end{enumerate}
In particular the ideal they generate is square-zero and contains a free $\Scal$-module of rank $2^{\aleph_0}$. The ring $\widehat M_k\otimes_{\ZZ}\QQ$ contains a square-zero ideal of $\QQ$-dimension at least $2^{\aleph_0}$.
\end{theorem}

Part (b) is a statement about infinite sums of geometric classes. Even if arbitrary Laurent series in the affine line are allowed, no finite list of stack classes can supply one of these sums by scalar combination. The classes in Theorem~\ref{main:finite}, in contrast, belong to $\Alg_k$. We do not claim infinite additive order for a particular one of those finite classes.

A third assertion, Theorem~\ref{odd:theorem}, gives a single family working simultaneously modulo all odd integers greater than one. For the finite representatives it is a tail of the family that works for a given modulus. The completed examples work without removing any member. The construction uses primitive values in cyclic summands of class groups, for which we give two sources in Section~\ref{sec:odd}.

\subsection{The earlier question and the coefficient convention}

Question 12.1 of \cite{ganz} asks whether a specified difference from a definite quaternion order survives all powers of $\LL$, and asks about reducedness of $M_k$, $\widehat M_k$ and $\Stk_k$. Theorem~\ref{main:finite} answers the three reducedness questions in the negative. The survival of that particular difference remains separate. The abelian surfaces used here have commutative complex multiplication on their elliptic factors. What we use about a product of the factors is the determinant of a projective module over a Dedekind domain.

There are two ways of bringing rational coefficients into the completion. The projections give a natural map
\begin{equation}\label{eq:twoQ}
 \left(\varprojlim_m M_k/F^mM_k\right)\otimes\QQ
 \longrightarrow
 \varprojlim_m\big((M_k/F^m M_k)\otimes\QQ\big).
\end{equation}
Theorem~\ref{main:large} concerns its source. To see the relevance of the distinction, consider the inverse system of finite products of cyclic groups $\ZZ/a_i\ZZ$ under truncation, with $a_i$ tending to infinity. Its inverse limit contains the sequence of residues of $1$, which has infinite order. Each finite stage becomes zero over $\QQ$. We will obtain separate cyclic tests inside motivic calculations. The example explains why we draw no conclusion here about the target of \eqref{eq:twoQ}.

\subsection{How the proof works}

We outline the construction before introducing the localizations in detail. The basic contrast is between two pieces of information about products of elliptic curves. A permutation action on coordinates can impose an exact relation on their classes, whereas an integral lattice can distinguish the individual terms of this relation. Both operations are needed.

\paragraph{From two finite groups to a zero product.}
Let $D_p$ be a plane over $\FF_p$, and let it act freely by translations on an abelian surface $A$. Compare the original surface, the quotients by its $p+1$ lines, and the quotient by the plane. Form the alternating expression
\[
              b_p(A)=[A]-\sum_{\ell}[A/\ell]+p[A/D_p].
\]
The coefficients sum to zero. All surfaces in this expression are isogenous and therefore indistinguishable by rational cohomology. The useful information is an equality of products. For different primes $p,q$ one has
\[
                    P_{p,q}(\LL)b_p(A)b_q(B)=0 .
\]
The polynomial is monic. To obtain it we use two finite sets with different fixed points but isomorphic integral permutation lattices. The lattices identify two tori. The sets determine the boundary strata in their coordinate spaces. Computing the two classes by these strata isolates exactly the product displayed above.

\paragraph{Putting the same difference on both sides.}
We want to take a square, but the primes must be different. Take elliptic curves parametrized by ideal classes in one imaginary quadratic field. The surface associated to an ideal $J$ has one fixed elliptic factor and one with lattice $J$. Taking a quotient by any line from a carefully chosen plane changes the ideal class by the same step. Denote that step by $s$. The quotient by the whole plane changes it by $s^2$. On the formal list of classes $b_p$ now acts as
\[
                  1-(p+1)s+ps^2=(1-s)(1-ps).
\]
The other prime above $p$ reverses the step. For the order of discriminant $-23$ these two expressions together recover $1-s$ by integer combinations. The same difference is thus available at two different primes. A third prime permits cancellation of the polynomial in the stack ring by a separate integral argument.

\paragraph{Remembering one summand after transfer.}
The isomorphisms just used live over a number field. Forgetting that field of definition gives a sum over embeddings after extension to $\CC$. These contributions could cancel in a class group. We first multiply by a further elliptic curve whose conjugates are pairwise nonisogenous. Its first cohomology specifies the embedding we wish to read. This also explains the use of threefolds when the product identity itself uses surfaces.

\paragraph{From cohomology to a finite ideal class.}
The mixed cohomology of the two kinds of elliptic factors contains a simple rational Hodge structure $T_{\QQ}$. Take integral Hodge morphisms from a fixed lattice in it to the cohomology of a smooth projective variety. This produces a module over the quadratic order. Take the ideal class of its determinant. The calculation on the chosen threefolds leaves a single nonprincipal ideal, with its sign determined by contravariance of cohomology. The same calculation in each relevant even degree assembles into a Laurent series commuting with $\LL$.

\paragraph{From finite orders to infinite order.}
For quadratic fields of prime discriminant of increasing absolute value, the class of a prime above two can have arbitrarily large order. We arrange a second prime in the same class and a residue class compatible with recovering $1-s$. A gap estimate for the zeros of the polynomials $P_{2,q}$ then permits a third prime. The resulting classes $u_j$ across different fields all have pairwise product zero in the stack ring. They have uniformly bounded virtual dimension. We can therefore form a convergent sum such as
\[
                             \sum_{j\ge1}\LL^{-j}u_j .
\]
Each finite-order test sees just one term, and no single nonzero integer kills all those values. Distributing the terms among many infinite subsets with finite pairwise intersections proves Theorem~\ref{main:large}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,
 block/.style={draw=ink,fill=ink!3,rounded corners,minimum height=13mm,
 text width=55mm,align=center,font=\small},
 line/.style={->,thick,sea}]
\node[block] (p) at (0,0) {Integral permutation\\lattices};
\node[block] (q) at (6.8,0) {Integral Hodge\\lattices};
\node[block] (r) at (0,-2) {Monic annihilator\\of products};
\node[block] (s) at (6.8,-2) {Nonzero ideal classes\\of growing orders};
\node[block] (t) at (3.4,-4) {Transferred products\\of elliptic curves};
\node[block] (u) at (3.4,-6) {Square-zero series\\of infinite order};
\draw[line] (p)--(r);\draw[line] (q)--(s);
\draw[line] (r)--(t);\draw[line] (s)--(t);\draw[line] (t)--(u);
\end{tikzpicture}
\caption{Two uses of integral structure. The left calculation proves vanishing of products. The right calculation tests the individual summands. The transfer is chosen so that both computations apply to the same classes.}
\end{figure}

\subsection{Relation to the literature}

The dimension filtration used for motivic integration occurs in work of Denef and Loeser \cite{dl} and the account by Looijenga \cite{loo}. The geometry of the quotient modulo $\LL$ is described in characteristic zero by Larsen and Lunts \cite{lar} through stable birational classes. That quotient and the localization used here retain different information. A map which kills $\LL$ cannot extend as a unital map to a nonzero ring after $\LL$ becomes invertible. This is one reason to construct the additive invariant directly on the localization.

Poonen \cite{poonen} used products of abelian varieties to produce zero divisors in the Grothendieck ring. Borisov \cite{bor} showed that the class of the affine line itself is a zero divisor. Thus nonvanishing before localization is a genuinely weaker conclusion than survival afterwards. The earlier nonreducedness result \cite{ganz} supplies a point of comparison for products whose classes coincide despite differences between factors. We use none of its nonvanishing statements as an input.

The geometric calculation draws on integral equivalence of permutation lattices and on formulas for classes of quasi-split tori. We discuss these precedents in Section~\ref{tor:start}. The passage from a product with two prescribed primes to a family of annihilators with no common residual zero uses the specific dependence on the orbit sizes in \eqref{tor:explicit}. The role of ideal classes in isomorphisms of products of elliptic curves is classical \cite{cmKani,cmRosen}. Here the necessary compatibility is between the ideal classes of line quotients at different rational primes. We use equality of varieties over one chosen field of definition before taking additive transfer.

For additive realizations we use Bittner's characteristic-zero presentation \cite{hdBit} and the integral Hodge approach of Efimov \cite{hdEf}. Efimov's Remark 3.9 treats further inversion of monic polynomials in $\LL$. Our continuity estimate gives a separate test at each filtration level, with direct-sum coefficients that distinguish conjugates. Ekedahl \cite{hdEk} provides both the description of the stack ring and a precedent for extending cohomological information to completed targets. Satriano and Sundbo \cite{ss} study integral cohomology as a motivic invariant in connection with $K$-equivalence. In the present examples the underlying cohomology groups of the elliptic products are free of the same ranks. We need the integral structure together with the Hodge decomposition and an action by endomorphisms. For a different arithmetic setting involving numerical invariants in positive characteristic see Annala, Satriano and Sundbo \cite{asy}. All our fields have characteristic zero, including when the detecting group has exponent three.

\section{The rings and their topology}\label{sec:fil}

Here a variety is a reduced separated scheme of finite type over a field. Connectedness, irreducibility and geometric connectedness are never required in forming the ring. We work in characteristic zero, so products and extensions of the ground field preserve reducedness. The group $R_k$ has a generator for each isomorphism class and relations
\[
               [X]=[Z]+[X\setminus Z]
\]
for closed reduced $Z\subset X$. Products over $k$ give multiplication with unit $[\Spec k]$. In particular a vector bundle of rank $a$ over $X$ has class $\LL^a[X]$ by finite stratification into trivial bundles. This argument requires no special relation for arbitrary torsors.

\subsection{The filtration is additive}

Give $M_k$ the decreasing filtration
\[
 F^m M_k=\left\langle [X]\LL^{-a}\ \middle|\ 
                 a\in\ZZ_{\ge0},\ \dim X-a\le -m\right\rangle_{\ZZ}
                 \quad(m\in\ZZ).
\]
For example $F^1$ includes $\LL^{-1}$, while $F^0$ contains $1$. Products of generators give $F^m F^n\subseteq F^{m+n}$, and $\LL^j F^m=F^{m-j}$ for all integers $j$. The $F^m$ are additive subgroups. Treating them as ideals would be incompatible with the invertibility of $\LL$.

For clarity we describe multiplication on the completion. Each compatible sequence of residues can be represented by a sequence $(a_i)$ in $M_k$ with $a_j-a_i\in F^i$ whenever $j\ge i\ge1$. Each such sequence is bounded above in virtual dimension. Indeed the first representative lies in some $F^{-d}$, $d\ge0$, and later ones differ from it by members of $F^1$. For two sequences bounded by $d$, the differences of their termwise products at $j\ge i$ belong to $F^{i-d}$ by writing
\[
               a_j b_j-a_i b_i=(a_j-a_i)b_j+a_i(b_j-b_i).
\]
Thus the products converge in the inverse limit and their value is independent of representatives by the same estimate. All ring identities follow by approximation. Write
\[
         \widehat F^m=\ker(\widehat M_k\longrightarrow M_k/F^m M_k).
\]
These kernels are the closures of the images of the corresponding groups. In fact every sufficiently deep representative of an element in the kernel belongs to $F^m$. Products of the closed subgroups satisfy the same dimension estimate. This proves continuity of multiplication, and the intersection of the $\widehat F^m$ is zero by definition. The kernel of $M_k\to\widehat M_k$ is $\bigcap_m F^m M_k$, which we need not identify.

The virtual dimension of a nonzero element of the completion is the least $d$ such that it belongs to $\widehat F^{-d}$. Such $d$ exists by the boundedness and intersection statements. Assign the value $-\infty$ to zero. The estimate on products is an upper bound. A pair of nonzero elements can have product zero, as we will see. For any extension $k\subset k'$ the class maps on the two uncompleted rings preserve the bounds because dimension is unchanged under extension of fields. They induce a continuous ring map of the completions.

\subsection{Scalars and stack classes}

The expression $\sum_{j\le N}a_j\LL^j$ converges for any integers $a_j$. This defines the scalar homomorphism $\Scal\to\widehat M_k$ used in the introduction. Multiplication agrees with formal convolution since for a fixed exponent there are only finitely many contributing pairs, and all smaller terms tend uniformly to zero in the dimension filtration. In particular every monic polynomial in $\LL$ becomes invertible. Its leading power is invertible, and dividing by this power leaves $1+w$ with $w\in\widehat F^1$. The series $\sum_{h\ge0}(-w)^h$ gives the inverse. We will also use the corresponding action of scalar series on series with coefficients in an abelian group. The same finiteness of the convolution defines that action without any multiplication on the coefficients.

\begin{lemma}\label{fil:scalar}
The canonical map from $M_k$ to its dimension completion factors through $\Stk_k$, and
\[
    \Alg_k=\Scal\cdot\im(R_k\to\widehat M_k)
           =\Scal\cdot\im(M_k\to\widehat M_k).
\]
All these identifications commute with ground field extension.
\end{lemma}
\begin{proof}
By Ekedahl's localization theorem \cite[Theorem 1.2]{hdEk},
\[
 \Stk_k\simeq R_k[\LL^{-1},(\LL^n-1)^{-1}:n\ge1].
\]
For this statement the stack ring uses the scissor relation and the vector bundle relation, and the stacks have affine geometric stabilizers. The factors arise from general linear groups. Choosing successively independent columns gives
\[
              [\GL_d]=\LL^{d(d-1)/2}\prod_{i=1}^d(\LL^i-1).
\]
In the completion $(\LL^n-1)^{-1}=\sum_{h\ge1}\LL^{-nh}$. All allowed denominators are therefore inverted by the scalar map. Each class of the localization is a finite sum of elements obtained from a class of varieties by these scalar multipliers. Conversely a variety is a stack with trivial stabilizers. This proves the equality of the three spans and the asserted functoriality.
\end{proof}

\subsection{Reading exact dimensions}

We will use the same convention for the degree of a series as for a Laurent polynomial, taking the largest exponent with nonzero coefficient. Suppose an additive homomorphism from $M_k$ to series satisfies a bound $\deg D(w)\le d-c$ on classes of virtual dimension at most $d$, for a fixed $c$. Its extension to the completion preserves the estimate because the set of series bounded above in a fixed degree is closed. Thus a coefficient in degree $e$ certifies a lower bound $e+c$ on virtual dimension. We shall have $c=2$. For a difference of threefolds the highest possible exponent is then $1$, so one coefficient in degree $1$ can both prove nonvanishing and exclude every expression of virtual dimension two.

In applying this observation we use only additive homomorphisms commuting with the action of $\LL$. The ideal class assigned to a lattice of morphisms is additive on direct sums. It would be unwarranted to multiply its values to test products in the ring. The vanishing of products will be proved geometrically before any such additive test is applied.

\section{Two primes and one annihilating polynomial}\label{tor:start}

We construct a relation between classes of quotients of abelian varieties by finite subgroups. The relation is integral in the original ring of varieties. Its origin is the difference between two ways of reading a permutation action. A coordinate torus sees its integral character lattice. The decomposition of an affine space by coordinate supports sees the finite set of coordinates itself. An integral isomorphism on the first side can therefore give an equation on the second.

The ingredients have independent precedents. Brauer relations for finite groups are studied in \cite{torBD}. Integral equivalence of permutation representations already occurs for intransitive actions in Conlon \cite{torConlon} and even for transitive actions in Scott \cite{torScott}. Our actions are intransitive. The class formula for quasi-split tori is due to R\"okaeus \cite[Theorems 4.20 and 5.2]{torRok}, with an equivariant and universal treatment by Bergh \cite[Theorems 1--3]{torBergh}. We give a direct calculation with supports over a torsor to specify how these ingredients combine. The point of the calculation here is to isolate a single product of quotient relations with a \emph{monic integer} multiplier, and to control that multiplier as the primes vary.

\subsection{The quotient relation}

For a prime $p$ write $D_p=(\ZZ/p\ZZ)^2$, considered as a constant group. A line $\ell\subset D_p$ is a subgroup of order $p$. There are $p+1$ lines. For a $D_p$-torsor $U_p\to B_p$ over a variety, with the indicated quotients existing as varieties, set
\begin{equation}\label{tor:bp}
 b_p(U_p)=[U_p]-\sum_{\ell\subset D_p,\ |\ell|=p}[U_p/\ell]
                 +p[U_p/D_p].
\end{equation}
Here $B_p=U_p/D_p$. In the application $U_p$ is an abelian variety and the action is by translations by rational torsion points. In particular the quotient maps in use are finite \'etale, and all intermediate finite \'etale covers in the calculation exist as varieties. We write $B_p$ only for the base in this section.

For distinct primes $p,q$ define $E_d(t)=t^d-1$. In products with the same argument we suppress $t$. The following formulas describe the entire dependence on the primes.
\begin{align}
 A_{p,q}(t)
 &=E_{p^2q^2}E_{p^2}^{q}E_{q^2}^{p}
   E_1^{pq}E_{pq}^{(p+1)(q+1)},\notag\\
 B_{p,q}(t)
 &=E_{p^2q}^{q+1}E_q^{p(q+1)}
   E_{pq^2}^{p+1}E_p^{q(p+1)},\notag\\
 P_{p,q}(t)&=\frac{B_{p,q}(t)-A_{p,q}(t)}{pq}.
 \label{tor:explicit}
\end{align}

\begin{theorem}\label{tor:main}
The polynomial $P_{p,q}$ has integer coefficients and is monic of degree
\[
                        2p(p+1)q(q+1)-1.
\]
For any two torsors as above over the same ground field $k$,
\begin{equation}\label{tor:vanish}
           P_{p,q}(\LL)\,b_p(U_p)b_q(U_q)=0
                    \quad\text{in }R_k .
\end{equation}
In particular $P=P_{2,3}$ has degree $143$.
\end{theorem}

One must justify the division in \eqref{tor:explicit} before evaluating in $R_k$. The fact that $pq$ times a class vanishes would generally be insufficient. The division below takes place in the Burnside ring calculation, using an orbit of coefficient one.

\subsection{Two actions indistinguishable away from one prime}

Write $\ZZ[D]$ for the permutation lattice on a finite set $D$ with its given group action. For the moment take a single prime $p$. Consider the $D_p$-sets
\[
 P_p^+=D_p\ \sqcup\ \coprod_{a=1}^p\{*_a\},
 \qquad
 P_p^-=\coprod_{\ell}D_p/\ell .
\]
The first summand on the left has the regular action, and the isolated points are fixed. Both sides have $p(p+1)$ elements.

\begin{lemma}\label{tor:local}
There is an integral $D_p$-linear homomorphism $f_p$ from $\ZZ[P_p^+]$ to $\ZZ[P_p^-]$ which becomes an isomorphism over $\ZZ[1/p]$.
\end{lemma}
\begin{proof}
Order the lines in any way. Send the basis vector at $x\in D_p$ to the sum of the basis vectors at its images $x+\ell$ in the line quotients. For $1\le a\le p$ send the vector at $*_a$ to the sum of all vectors of the $a$th quotient. This is an integral equivariant map.

Work over $\ZZ[1/p]$. In the group algebra write
\[
                    e_H=\frac{1}{|H|}\sum_{x\in H} x
\]
for a subgroup $H$. For distinct lines $\ell,\ell'$ we have $e_\ell e_{\ell'}=e_{D_p}$ because each element is a unique sum of elements of the two lines. Also
\[
                    \sum_{\ell}e_\ell=1+p e_{D_p}.
\]
Indeed each nonidentity group element lies on a unique line, while the identity lies on all $p+1$. The $p+2$ idempotents
\[
                    e_{D_p},\quad e_\ell-e_{D_p}\quad(\ell\text{ a line})
\]
are pairwise orthogonal and sum to one.

The $e_\ell$-part of the regular lattice over this base maps isomorphically to the quotient lattice on $D_p/\ell$. An inverse takes a coset to the average of its $p$ lifts. It follows that the summand for $e_\ell-e_{D_p}$ maps isomorphically to the augmentation kernel of that quotient. Its components in the other quotients are zero because the image of $\ell$ in each of them acts transitively. This accounts for all nonconstant summands.

On the constant part, use as basis the sum of all regular basis vectors and the $p$ isolated vectors. In the target take the constant vector of each line quotient. The first column consists of $p$ in each position. The remaining columns are the first $p$ coordinate vectors. The determinant is $\pm p$, a unit over the chosen base. This proves the assertion.
\end{proof}

The averaging here concerns integral lattices with one prime inverted. It imposes no choice of roots of unity in the ground field of the varieties.

\subsection{An integral isomorphism by combining the two primes}

Put $G=D_p\times D_q$. The two $G$-sets of interest are
\begin{align*}
 S&=(P_p^+\times P_q^+)\ \sqcup\ (P_p^-\times P_q^-),\\
 T&=(P_p^+\times P_q^-)\ \sqcup\ (P_p^-\times P_q^+).
\end{align*}
The two factors of $G$ act separately on the two coordinates. The common cardinality is $n=2p(p+1)q(q+1)$.

\begin{lemma}\label{tor:integral}
The lattices $\ZZ[S]$ and $\ZZ[T]$ are isomorphic over $\ZZ[G]$.
\end{lemma}
\begin{proof}
Write $M_\pm=\ZZ[P_p^\pm]$ and $N_\pm=\ZZ[P_q^\pm]$. Use the maps $f=f_p:M_+\to M_-$ and $g=f_q:N_+\to N_-$. By Lemma~\ref{tor:local}, for some nonnegative integers $a,b$ the reverse maps
\[
             f'=p^a f^{-1},\qquad g'=q^b g^{-1}
\]
are integral on their respective lattices. The composites in either order are $p^a$ and $q^b$ times the corresponding identities. Choose $u,v\in\ZZ$ with $up^a+vq^b=1$.

Use the order of summands defining $S$ and $T$, and suppress identity tensor factors. The maps
\[
 \begin{pmatrix}g&uf'\\ f&-vg'\end{pmatrix},
 \qquad
 \begin{pmatrix}vg'&uf'\\ f&-g\end{pmatrix}
\]
go from $\ZZ[S]$ to $\ZZ[T]$ and back, respectively. For example the first column of the first matrix takes $M_+\otimes N_+$ to $M_+\otimes N_-$ and $M_-\otimes N_+$. In either composite the off-diagonal terms cancel, as maps on the two different tensor factors commute. Each diagonal term is multiplication by $up^a+vq^b$. This gives mutually inverse integral equivariant maps.
\end{proof}

The simultaneous use of the two primes has turned two isomorphisms with denominators into one integral change of basis. A merely rational isomorphism of character lattices could instead produce an isogeny of tori, which would not give the equality of variety classes we need.

\section{From the lattice to quotient classes}\label{tor:support}

We prove the class identity first in a combinatorial form, so that no cancellation in a Grothendieck ring of varieties is needed. This also makes precise the role of relative versus absolute products.

\subsection{Torsors and coordinate supports}

Let $G$ now be any finite group. Write $\mathcal B(G)$ for the Burnside ring, with addition given by disjoint union and multiplication by Cartesian product with diagonal action. Its additive group is free on transitive sets up to isomorphism. A left $G$-set $D$ gives a split torus
\[
                         \mathbb T_D=(\mathbb G_m)^D
\]
over the ground field, with the coordinates permuted by $G$. Its characters are Laurent monomials, and its character lattice is precisely $\ZZ[D]$. An integral isomorphism of the character lattices gives an equivariant isomorphism of these tori in the opposite direction. Indeed one sends each coordinate to the Laurent monomial prescribed by the lattice map. Negative exponents are regular on the torus, and the inverse integer matrix supplies the inverse morphism.

Fix a right $G$-torsor $U\to B$ as above and write $U\times^G Z$ for the quotient with $(ug,z)$ identified with $(u,gz)$. Define
\[
 \rho_U:\mathcal B(G)\longrightarrow R_k,\qquad
       [D]\longmapsto[U\times^G D].
\]
This is an additive map. In particular $\rho_U([G/H])=[U/H]$ and $\rho_U(1)=[B]$. The simultaneous twist of a product corresponds to a product over $B$. After forgetting the map to $B$, we will use only additivity. For $Q(t)=\sum_i c_i t^i$ with $c_i\in\mathcal B(G)$ put
\[
                     \rho_U[Q]=\sum_i \rho_U(c_i)\LL^i .
\]
If $P$ has coefficients in $\ZZ$, this notation gives $\rho_U[P Q]=P(\LL)\rho_U[Q]$ by distributivity.

For $H\le G$, induction sends an $H$-set $Z$ to $G\times^H Z$, giving an additive map $\operatorname{Ind}_H^G$ of Burnside groups. Its compatibility with the torsor is the identification
\[
           U\times^G(G\times^H Z)\simeq U\times^H Z
\]
induced by $(u,g,z)\mapsto(ug,z)$. On the right we use $U$ as an $H$-torsor over $U/H$.

Define a polynomial $Q_D^G(t)\in\mathcal B(G)[t]$ recursively. Set $Q_\varnothing^G=1$. For nonempty $D$ choose representatives $J$ of the $G$-orbits of proper subsets of $D$, including the empty subset. With $G_J$ the setwise stabilizer, set
\begin{equation}\label{tor:rec}
 Q_D^G(t)=t^{|D|}-\sum_J\operatorname{Ind}_{G_J}^G Q_J^{G_J}(t).
\end{equation}
Induction acts on the coefficients. Changing representatives conjugates the stabilizer and transports the subset, with the same induced class. The recursion therefore depends only on the isomorphism class of $D$. Its leading coefficient is the one-point set. When the group is clear we omit the superscript.

\begin{proposition}\label{tor:torus}
For any $D$ and $U$ as above,
\[
                     [U\times^G\mathbb T_D]=\rho_U[Q_D^G].
\]
\end{proposition}
\begin{proof}
For the empty set both sides equal $[B]$. For a general set, twisting the affine coordinate space by the torsor gives a vector bundle on $B$. Indeed the permutation action provides descent data for a free module after the finite \'etale base change $U\to B$. The descended locally free sheaf gives the asserted vector bundle. Its total space has class $\LL^{|D|}[B]$ by a finite stratification trivializing it.

Stratify the original affine space by the support of a coordinate vector, meaning the subset of coordinates with nonzero value. The union of strata with at most $j$ nonzero coordinates is closed, being a finite union of coordinate subspaces. Among strata of a fixed support size, each specified support gives an open and closed piece in that layer. We may therefore group them by orbits of supports and descend the resulting invariant stratification. For a support $J$ the orbit of its stratum is $G\times^{G_J}\mathbb T_J$. After twisting, its class is the class of $U\times^{G_J}\mathbb T_J$. For proper $J$, induction on the size of the set identifies this class with the evaluation of the corresponding summand in \eqref{tor:rec}. Subtracting them leaves the full support, as required.
\end{proof}

\subsection{Marks and the orbit formula}

For a subgroup $H\le G$ the mark $m_H$ sends a finite $G$-set to the cardinality of its $H$-fixed part. Marks are ring homomorphisms and are constant on conjugacy classes of subgroups. Taken together they are injective. In fact the matrix with entries $m_H(G/K)$, indexed by representatives of conjugacy classes of subgroups, has a nonzero entry only if $H$ is conjugate into $K$. Ordering by size makes it triangular with diagonal entries $|N_G(H)/H|$. In particular it is invertible over $\QQ$, and the Burnside group has no torsion.

\begin{lemma}\label{tor:mark}
For each subgroup $H$,
\[
       m_H Q_D^G(t)=\prod_{O\in H\backslash D}(t^{|O|}-1).
\]
\end{lemma}
\begin{proof}
Here $H\backslash D$ indexes the orbits, including orbits of size one. For a subgroup $L\le G$ and a finite $L$-set $Z$ the $H$-fixed points in $G\times^L Z$ project to $H$-fixed cosets in $G/L$. The fiber over $gL$ contributes $m_{g^{-1}Hg}(Z)$, because $g^{-1}Hg$ lies in $L$. This rule extends additively to all coefficients. For $L=G_J$ the fixed cosets correspond to $H$-stable translates of $J$. Taking the marks in \eqref{tor:rec} therefore counts every proper $H$-stable subset exactly once. Applying induction inside those subsets gives
\[
 m_H Q_D^G(t)= t^{|D|}
     -\sum_{\mathcal A\subsetneq H\backslash D}
                \prod_{O\in\mathcal A}(t^{|O|}-1).
\]
Expanding the product of $1+(t^{|O|}-1)$ over all orbits proves the formula, including the initial case.
\end{proof}

A single mark formula also explains the first nonleading coefficient. The coefficient of $t^{|D|-1}$ is minus the number of singleton orbits, hence equals $-m_H(D)$. By injectivity it follows that the coefficient in the Burnside ring is $-[D]$ for every nonempty $D$.

\subsection{Isolating one relation integrally}

The following general version separates the argument about marks from the choice of primes. Say that a nonzero element of the additive Burnside group is primitive as a lattice vector if the coefficients of its transitive orbits have gcd one.

\begin{proposition}\label{tor:principle}
Let $S,T$ be finite $G$-sets of the same positive cardinality $n$ whose integral permutation lattices are isomorphic. Suppose $r=[S]-[T]$ is primitive as a lattice vector and $m_H(r)=0$ for every proper subgroup $H<G$. Then $m_G(r)\ne0$ and
\[
       Q_T^G-Q_S^G=P(t)r,\qquad
       P(t)=
       \frac{\prod_{O\in G\backslash T}(t^{|O|}-1)
               -\prod_{O\in G\backslash S}(t^{|O|}-1)}{m_G(r)}
\]
for a monic polynomial in $\ZZ[t]$ of degree $n-1$. For every torsor as in Proposition~\ref{tor:torus} one has $P(\LL)\rho_U(r)=0$.
\end{proposition}
\begin{proof}
The first assertion follows from injectivity of all marks. On restriction to a proper $H$, the two sets have the same marks at every subgroup of $H$. They are thus equal in $\mathcal B(H)$ and in fact are isomorphic $H$-sets, by uniqueness of the decomposition into transitive orbits. Lemma~\ref{tor:mark} gives $m_H(Q_T-Q_S)=0$ for each such $H$.

Over $\QQ$ the space of elements whose proper marks vanish has dimension one by the triangular mark matrix. Thus every coefficient of $Q_T-Q_S$ is a rational multiple of $r$. A rational multiple of a primitive lattice vector belongs to the lattice only if its multiplier is integral, by a B\'ezout combination of its coordinates. This gives $P\in\ZZ[t]$. The $G$-mark gives the displayed formula. The leading terms of degree $n$ cancel and the coefficient of degree $n-1$ in the difference is precisely $r$. Hence the polynomial is monic.

The lattice isomorphism identifies the two tori equivariantly, so their twists by $U$ are isomorphic. Proposition~\ref{tor:torus} now gives $0=\rho_U[Q_T-Q_S]=P(\LL)\rho_U(r)$.
\end{proof}

\subsection{Proof of the two-prime theorem}

Return to the sets of Lemma~\ref{tor:integral}. For $D_p$, the marks of the virtual set $r_p=[P_p^+]-[P_p^-]$ have the following three values.
\[
\begin{array}{c|rrr}
 H&1&\text{line}&D_p\\ \hline
 m_H(P_p^+)&p(p+1)&p&p\\
 m_H(P_p^-)&p(p+1)&p&0\\ \hline
 m_H(r_p)&0&0&p
\end{array}
\]
Indeed a line fixes the isolated points on the positive side, and fixes every coset of itself and no coset of a different line on the negative side. The same formula applies with $q$ in place of $p$.

\begin{proof}[Proof of Theorem~\ref{tor:main}]
Every subgroup of $G=D_p\times D_q$ is the product of subgroups of the two factors. Given an element of a subgroup, its two components separately belong to that subgroup by taking integer multiples congruent to one modulo one prime and zero modulo the other. The virtual set $r=[S]-[T]$ is the external product of $r_p$ and $r_q$, so all its proper marks vanish and $m_G(r)=pq$. The regular $G$-orbit occurs once in $S$ and never in $T$, giving the primitivity needed in Proposition~\ref{tor:principle}.

For clarity, we list the $G$-orbit sizes with their multiplicities. Every entry comes from the product of one orbit in each factor.
\[
\begin{array}{c|r|r}
\text{summand}&\text{size}&\text{multiplicity}\\ \hline
 P_p^+\times P_q^+&p^2q^2&1\\
                 &p^2&q\\
                 &q^2&p\\
                 &1&pq\\
 P_p^-\times P_q^-&pq&(p+1)(q+1)\\ \hline
 P_p^+\times P_q^-&p^2q&q+1\\
                  &q&p(q+1)\\
 P_p^-\times P_q^+&pq^2&p+1\\
                  &p&q(p+1)
\end{array}
\]
In Proposition~\ref{tor:principle} the first five rows give the product for $S$, the last four that for $T$. These are exactly $A_{p,q}$ and $B_{p,q}$ of \eqref{tor:explicit}. This proves the integrality and degree assertions.

Finally use the product torsor $U=U_p\times_k U_q$ over $B_p\times_k B_q$. For sets $X,Y$ of the two respective groups there is an isomorphism
\[
 U\times^{G}(X\times Y)\simeq
              (U_p\times^{D_p} X)\times_k(U_q\times^{D_q}Y).
\]
It is induced by the projections and is an isomorphism after trivializing both torsors. Apply this identity termwise to the external product. We have $\rho_{U_p}(r_p)=b_p(U_p)$ since the regular orbit gives $U_p$, a line quotient orbit gives $U_p/\ell$, and the fixed points each give $B_p$. The formula for $q$ is identical. Thus $\rho_U(r)=b_p(U_p)b_q(U_q)$, proving \eqref{tor:vanish}.
\end{proof}

\begin{corollary}\label{tor:completion}
In the dimension completion the product $b_p(U_p)b_q(U_q)$ vanishes for distinct primes. For any family of such torsors at each of a collection of primes, the ideals generated by their $b_p$ classes in the completion have pairwise zero products at distinct primes.
\end{corollary}
\begin{proof}
For $d=\deg P_{p,q}$, write
\[
             \LL^{-d}P_{p,q}(\LL)=1+w
\]
where $w$ is an integral combination of strictly negative powers of $\LL$. Since $w^j\in F^j M_k$, the geometric series $\sum_{j\ge0}(-w)^j$ is inverse to $1+w$ in the completion. Thus one can cancel the polynomial in \eqref{tor:vanish} there. Distributivity gives the assertion for the ideals.
\end{proof}

The corollary gives no assertion about products at the same prime. To obtain square-zero classes we will need a construction that expresses related elements by quotient formulas for different primes. The numerical freedom in Theorem~\ref{tor:main} has another use, which we treat first.

\section{Removing the polynomial after stack localization}\label{tor:extras}

A monic polynomial becomes a unit in the dimension completion, where its reciprocal is given by an infinite series. For the localization in which $\LL$ and the $\LL^n-1$ are inverted, this argument is unavailable. Instead two integral permutation relations suffice. We give an explicit short certificate. Its last step matters for detecting classes of finite order, since a calculation over $\QQ$ alone could lose exactly the class of interest.

\begin{theorem}\label{tor:bez}
Let $A$ be a commutative ring and $t\in A$ a unit such that $t^n-1$ is invertible in $A$ for every $n>0$. Then
\[
                 \big(P_{2,3}(t),P_{2,29}(t)\big)=A.
\]
The same conclusion holds with the second generator multiplied by any nonzero integer. Consequently a module element killed by both polynomials, even with this multiplier on the second, is zero.
\end{theorem}

\begin{lemma}\label{tor:finite}
Suppose $R\in\ZZ[T]$ is monic of positive degree with constant coefficient $\pm1$. Suppose $B\in\ZZ[T]$ is relatively prime to $R$ over $\QQ$. Then $R(t)$ and $B(t)$ generate $A$ for every $A,t$ as above.
\end{lemma}
\begin{proof}
Clear denominators in a polynomial B\'ezout identity over $\QQ$ to obtain a positive integer $d\in(R,B)\subseteq\ZZ[T]$. For $d=1$ this suffices. Otherwise the ring
\[
                     (\ZZ/d\ZZ)[T]/(R)
\]
is finite by monicity. The class of $T$ is a unit by the constant coefficient condition. Therefore $T^n-1$ lies in $(d,R)$ for some positive $n$, and hence in $(B,R)$. Evaluate at $t$.
\end{proof}

This step uses neither a uniform bound on exponents $n$ nor division by a nonzero integer in $A$.

\subsection{A calculation of degree sixteen}

Write $\Phi_j(T)$ for the $j$th cyclotomic polynomial and put
\begin{align*}
 R(T)={}&T^{16}-T^{15}+T^{14}-3T^{13}+T^{12}+2T^{11}\\
       &\qquad -4T^8+2T^5+T^4-3T^3+T^2-T+1 .
\end{align*}
We have the polynomial identity
\begin{equation}\label{tor:factor}
 P_{2,3}(T)=T\Phi_1^{26}\Phi_2^{16}\Phi_3^{15}\Phi_4^4
              \Phi_6^7\Phi_9^3\Phi_{10}\Phi_{12}\Phi_{18}R(T),
\end{equation}
where every cyclotomic factor has argument $T$. For a verification, put $E_j=T^j-1$. The difference in the numerator of \eqref{tor:explicit} is
\[
             E_{12}^4 E_3^8 E_{18}^3 E_2^9
             - E_{36} E_4^3 E_9^2 E_1^6 E_6^{12}.
\]
Writing $E_j=\prod_{i\mid j}\Phi_i$ and taking common factors gives \eqref{tor:factor} by multiplication after dividing by six. No irreducibility assertion about $R$ is necessary.

We check that $P_{2,29}$ is relatively prime to $R$ over $\QQ$ by reduction modulo five. In $\FF_5[T]/(R)$ the numerator $58P_{2,29}$ is the difference
\begin{align*}
     &E_{116}^{30} E_{29}^{60} E_{1682}^{3} E_2^{87}\\
     &\hspace{12mm}{}- E_{3364} E_4^{29} E_{841}^2 E_1^{58} E_{58}^{90}.
\end{align*}
Its remainder in increasing coefficient order is
\[
 (1,4,3,1,0,3,2,0,2,0,2,1,0,3,4,2).
\]
For reproducibility one can obtain this vector starting each product at $1$, and for each of the $e$ copies of $E_j$ in $E_j^e$ applying $v\mapsto T^jv-v$ and taking the monic remainder modulo $R$. Start the ordinary Euclidean algorithm with $R$ and the displayed vector. The degrees and leading coefficients of successive divisors, without rescaling, are
\[
\begin{array}{c|rrrrrrrrrrr}
 \deg &15&14&13&12&11&9&7&5&4&3&0\\
 \text{coefficient}&2&3&2&1&1&1&4&1&2&2&4 .
\end{array}
\]
The nonzero constant proves coprimality modulo five. Any nonconstant common divisor in characteristic zero could be taken monic integral by Gauss's lemma, since $R$ is monic. Its reduction would still have positive degree, giving a contradiction.

\begin{proof}[Proof of Theorem~\ref{tor:bez}]
All factors of $T^n-1$ in $\ZZ[T]$ evaluate to units at $t$, so \eqref{tor:factor} shows $(P_{2,3}(t))=(R(t))$. The coprimality just verified persists over $\QQ$ after multiplying $P_{2,29}$ by any nonzero integer. Apply Lemma~\ref{tor:finite}.
\end{proof}

In particular, when a product in a Grothendieck ring is killed by these two polynomials in $\LL$, its vanishing in the stack localization follows directly. There is no need for an injectivity statement relating the localization and its image in the dimension completion.

\section{Separating the annihilators as the second prime varies}
\label{sec:separate}

For the infinite-order construction we will need many different imaginary quadratic fields. The specific pair of polynomials in Theorem~\ref{tor:bez} is useful for a fixed field. It is unreasonable to require that the same three rational primes represent the same ideal class in all our fields. We therefore prove a uniform version with a choice of the second prime in a prescribed set.

\begin{theorem}\label{sep:main}
Fix a prime $p$ and let $\mathcal Q$ be any set of primes different from $p$ for which $\sum_{q\in\mathcal Q}1/q$ diverges. For any given $q_0\in\mathcal Q$, one can choose a second $q_1\in\mathcal Q$ such that
\[
                     (P_{p,q_0}(t),P_{p,q_1}(t))=A
\]
in every commutative ring $A$ with $t$ and $t^d-1$ units for every $d\ge1$. In fact the exceptional choices of $q_1\le X$ number $O_{p,q_0}(1+\log X)$.
\end{theorem}

This argument exploits the exponents in the orbit formula \eqref{tor:explicit}. At a fixed algebraic number outside the unit circle, the normalized quotient of the two orbit products is exponentially close to a power of a fixed algebraic number. A lower bound arising just from its norm suffices because we only need to avoid a sparse set of primes.

\subsection{A gap estimate for the second prime}

\begin{lemma}\label{sep:gap}
Suppose $\alpha\ne0$ is algebraic and is not a root of unity. For fixed $p$, the primes $q\le X$ distinct from $p$ for which $P_{p,q}(\alpha)=0$ number $O_{\alpha,p}(1+\log X)$.
\end{lemma}
\begin{proof}
If there is any such zero then $\alpha$ is an algebraic integer by Theorem~\ref{tor:main}. It has a conjugate of absolute value greater than one. Indeed, if all conjugates had modulus at most one, the polynomials formed by taking their $m$th powers as roots would be monic integer polynomials of fixed degree with bounded coefficients. There would be only finitely many possible roots as $m$ varies, forcing $\alpha$ to be a root of unity. The equations defining the zeros are rational, so we may replace $\alpha$ by a conjugate and assume $|\alpha|>1$.

Put $z=\alpha^{-1}$, $\rho=|z|<1$ and
\[
                   c=\frac{(1-z^p)^{p+1}}
                              {(1-z^{p^2})(1-z)^p}.
\]
All factors are nonzero. The two products in \eqref{tor:explicit} have equal degree. Divide out their leading powers and take their ratio. This gives
\begin{align*}
 \frac{B_{p,q}(\alpha)}{A_{p,q}(\alpha)}
     &=c^q R_q,\\
 R_q &=
 \frac{(1-z^{p^2q})^{q+1}(1-z^q)^{p(q+1)}
           (1-z^{pq^2})^{p+1}}
      {(1-z^{p^2q^2})(1-z^{q^2})^p
           (1-z^{pq})^{(p+1)(q+1)}} .
\end{align*}
The unique term of first order in $z^q$ comes from the middle numerator factor. For fixed $p$ and $z$, as $q$ increases,
\begin{equation}\label{sep:estimate}
              R_q=1-p(q+1)z^q+O(q^2\rho^{2q}).
\end{equation}
For the middle factor this follows by bounding the remaining binomial sum by $\sum_{j\ge2}(p(q+1)\rho^q)^j/j!$. Every other factor before inversion differs from one by $O(q\rho^{2q})$ because its basic exponent is at least $2q$. Inverting the denominator preserves this last bound for large $q$.

At a zero we must have $c^q=R_q^{-1}$. Thus
\[
                        |c^q-1|\le C q\rho^q
\]
for a fixed constant $C$ and all sufficiently large zeros. If $c$ is a root of unity, this forces $c^q=1$ at all such zeros. But \eqref{sep:estimate} implies $R_q\ne1$ eventually, since the ratio of the error bound to $p(q+1)\rho^q$ tends to zero. In this case there are only finitely many zeros.

Otherwise there is a constant $D>1$ such that
\begin{equation}\label{sep:norm}
                           |c^h-1|\ge D^{-h}\quad(h\ge1).
\end{equation}
Take a positive integer $b$ making $bc$ integral. The algebraic integer $(bc)^h-b^h$ has nonzero integral norm from $\QQ(c)$. Each conjugate other than the one being estimated has absolute value at most $(2\max\{b,|\sigma(bc)|\})^h$. Dividing the resulting bound for the chosen conjugate by $b^h$ proves \eqref{sep:norm}.

Let $q<q'$ be two sufficiently large zeros. Since $|c^q|\ge1/2$ and $s\rho^s$ is eventually decreasing,
\[
       D^{-(q'-q)}\le |c^{q'-q}-1|
       \le 2\bigl(|c^{q'}-1|+|c^q-1|\bigr)\le4Cq\rho^q .
\]
Taking logarithms gives $q'-q\ge\epsilon q$ for some $\epsilon>0$ independent of the two zeros once $q$ is large. These indices grow at least geometrically, proving the bound.
\end{proof}

\subsection{An integral consequence}

\begin{proof}[Proof of Theorem~\ref{sep:main}]
Both orbit products in \eqref{tor:explicit} have the same even number of factors, namely $2(p+1)(q+1)$. Only $A_{p,q}$ contains $E_1$ as a listed factor, with exponent $pq$. Each other $E_d$ has zero linear coefficient. Thus $P_{p,q}$ has zero constant term and coefficient one on $t$. Divide $P_{p,q_0}$ by $t$ and remove all its cyclotomic factors with their multiplicities. The remaining polynomial $R$ is monic integral with constant term $\pm1$. If it is constant there is nothing to show.

For each of its finitely many distinct complex roots, Lemma~\ref{sep:gap} bounds the number of primes that give a common zero. The union of these exceptional sets has convergent sum of reciprocals, for instance by grouping primes into intervals $[2^j,2^{j+1})$. Thus one may choose $q_1$ in the prescribed set outside the union and different from $q_0$. Then $R$ and $P_{p,q_1}$ are relatively prime over $\QQ$. Lemma~\ref{tor:finite} applies. The removed factors all evaluate to units in $A$, as required.
\end{proof}

This selection depends only on the primes. In particular it can be made before adjoining the fields of definition of any torsion points. That order of choices will keep the transfer finite.

\section{Prime quotients of surfaces with complex multiplication}
\label{cm:section}

We need two features of translation actions on abelian surfaces.
Every line in the acting group should produce the same isomorphism
class of quotient, and two primes should give the same permutation
of a short list of isomorphism classes. For the second feature we can
also use the inverse permutation. Using both permutations will
remove an integer factor from the annihilator.

The distinction between an isomorphism and an isogeny matters at
every step. All the surfaces used for one quadratic field are isogenous.
An isogeny alone would give none of the identities of classes that
we use below. Isomorphisms of products of CM curves have a rich
classification, including different endomorphism orders
\cite{cmKani,cmRosen}. Only the maximal-order case is needed here.
We supply the lattice calculation to specify the direction of the
ideal classes, including the class of a quotient by a subgroup.

\subsection{Ideal lattices and complex products}

Initially let $K\subset\CC$ be any imaginary quadratic field and
$\OO$ its maximal order. For an invertible fractional ideal $J$ write
$\operatorname{cl}(J)$ for its ideal class, written multiplicatively
in this section. Use the notation
\[
                 E_J=\CC/J,\qquad A_J=E_{\OO}\times E_J .
\]
We recall the CM facts in use \cite{cm18,cm21}. The curves $E_J$
represent all complex elliptic curves with endomorphism ring
isomorphic to $\OO$. Indeed on a uniformizing lattice of such a
curve the endomorphisms act by scalars. Their rational span in
$\CC$ is the same imaginary quadratic field for either embedding,
and the order is maximal. The rational span of the lattice has
dimension one over that field. After a scalar change the lattice
is therefore a fractional $\OO$-ideal. Conversely an invertible
ideal has multiplier ring $\OO$, since $\alpha J\subset J$ implies
$\alpha\OO\subset\OO$ after multiplication by $J^{-1}$.
An isomorphism of elliptic curves acts on the lattices by a scalar,
necessarily in $K$ when both lattices are ideals. Thus the class
of the ideal determines the isomorphism class exactly.
The integrality theorem for singular moduli
\cite[Corollary 21.13]{cm21} implies that their $j$-invariants
are algebraic integers. We can choose models over number fields.

\begin{lemma}[Determinant of a lattice]\label{cm:steinitz}
Let $\Lambda\subset K^m$ be a finitely generated full $\OO$-lattice
and use a $K$-basis to regard $\bigwedge_{\OO}^m\Lambda$ as a
fractional ideal $\det\Lambda$. Its class is independent of the basis.
If $\operatorname{cl}(\det\Lambda)=\operatorname{cl}(J)$ then
\[
                     \CC^m/\Lambda \simeq E_{\OO}^{m-1}\times E_J .
\]
\end{lemma}

\begin{proof}
A basis change multiplies the determinant ideal by a nonzero scalar
in $K$. Project onto one coordinate. The image is a fractional ideal,
which is projective because $\OO$ is Dedekind, so the projection
splits over $\OO$. Induction decomposes the lattice into a direct
sum of fractional ideals. To combine two such ideals $J_1,J_2$,
first rescale to integral representatives which are relatively prime.
After making $J_1$ integral, choose a nonzero $\alpha\in J_2^{-1}$
outside $\mathfrak p J_2^{-1}$ for each prime $\mathfrak p$ dividing
$J_1$. The Chinese remainder theorem gives this choice. Then
$\alpha J_2$ is integral and coprime to $J_1$.
For the rescaled representatives, addition onto $\OO$ gives a split
surjection $J_1\oplus J_2\to\OO$ whose kernel is isomorphic to
$J_1\cap J_2=J_1J_2$. Combining the ideals proves the Steinitz
decomposition $\Lambda\simeq\OO^{m-1}\oplus J$.

The resulting module isomorphism is induced by a $K$-linear map
on the rational spans. Its complex-linear extension identifies the
complex tori. These are abelian varieties, and the analytic group
isomorphism is algebraic by the algebraicity of the graph in a
projective product.
\end{proof}

In particular, for all fractional ideals one has
\begin{equation}\label{cm:products}
 E_I\times E_J\simeq A_{IJ},\qquad
 A_I\times A_J\simeq E_{\OO}^3\times E_{IJ}.
\end{equation}
These statements make no assertion about preserving a product
polarization. The class of an abelian variety in the Grothendieck
ring forgets any such choice.

\subsection{Quotients by one prime ideal}

\begin{lemma}\label{cm:quotient}
Let $p$ split in $K$ and let $\mathfrak p$ be either prime above it.
On $A_J$ the group $A_J[\mathfrak p]$ of points killed by every
element of $\mathfrak p$ is isomorphic to $D_p=(\ZZ/p)^2$.
All its lines are $\OO$-stable. For a subgroup $H$ of dimension
$d$ over $\FF_p$ one has
\[
                 A_J/H\simeq A_{\mathfrak p^{-d}J}.
\]
In these formulas the action is by translations.
\end{lemma}

\begin{proof}
Write $\Lambda=\OO\oplus J$. If $v\in\CC^2$ represents a point in
$A_J[\mathfrak p]$, then $pv\in\Lambda$, hence $v\in K^2$. The
condition $\mathfrak p v\subset\Lambda$ cuts out exactly the lattice
$\mathfrak p^{-1}\Lambda$. Its quotient by $\Lambda$ is supported
at $\mathfrak p$. Locally at this prime the lattice is free of rank
two, so the quotient is two-dimensional over $\OO/\mathfrak p=\FF_p$.
Since the action factors through this field, every additive subgroup
is an $\OO$-submodule.

Take the inverse image $\Lambda_H$ of $H$ in $\mathfrak p^{-1}\Lambda$.
The analytic quotient is $\CC^2/\Lambda_H$. The identity map on
$\CC^2$ induces a surjective homomorphism with finite kernel $H$.
It is algebraic, and identifies the target with the usual quotient
of the abelian variety by $H$ in characteristic zero. Away from
$\mathfrak p$ the lattices $\Lambda_H$ and $\Lambda$ agree. At
$\mathfrak p$ lift a basis adapted to the subspace $H$ to a basis
of the localized lattice $\mathfrak p^{-1}\Lambda$. Relative to
$\Lambda$ precisely $d$ basis directions have acquired a factor
equal to the inverse uniformizer. It follows that
\[
             \det\Lambda_H=\mathfrak p^{-d}\det\Lambda .
\]
Apply Lemma~\ref{cm:steinitz}.
\end{proof}

The sign of the exponent here will matter. For $d=1$, the line
quotient enlarges the original lattice by index $p$, so its
determinant ideal is obtained by multiplication by the inverse
prime. Replacing $\mathfrak p$ by its conjugate reverses the
change in the class group since
$\mathfrak p\overline{\mathfrak p}=p\OO$.

\subsection{Conjugation and a common field of definition}

For a complex elliptic curve $E$ with multiplier ring $\OO$ let
$\eta(E)$ denote its lattice class in $\Cl(\OO)$. Use the action
on coefficients convention for Galois conjugation. For
$\sigma\in\Gal(\overline\QQ/\QQ)$ put $\sigma J=\{\sigma x:x\in J\}$.
It is either $J$ or $\overline J$ according to $\sigma|_K$.
In the class group conjugation is inversion.

\begin{lemma}\label{cm:galois}
For the algebraic models above let $d_\sigma=\eta(E_{\OO}^\sigma)$.
Then
\[
 \eta(E_J^\sigma)=d_\sigma\operatorname{cl}(\sigma J),\qquad
 A_J^\sigma\simeq A_{D_\sigma^2\sigma J}
 \quad\text{where }\operatorname{cl}(D_\sigma)=d_\sigma .
\]
For any finite list of rational primes and of ideal classes, these
identifications, the product identifications \eqref{cm:products},
and the quotients of Lemma~\ref{cm:quotient} can be made over one
finite Galois extension $F/\QQ$ containing $K$. We can require all
the finite translation groups in the list to be constant over $F$.
\end{lemma}

\begin{proof}
The endomorphisms of the complex curves in this discussion are
defined over $\overline\QQ$. To see this, a nonzero endomorphism
is an isogeny and its kernel is a finite subgroup of torsion points,
all algebraic. The quotient by the kernel is defined over
$\overline\QQ$. An isomorphism of elliptic curves with origins over
$\CC$ between two models over $\overline\QQ$ is algebraic over
$\overline\QQ$, as follows by comparing short Weierstrass equations
via the scalar change of variables. Thus conjugation transports the
entire endomorphism ring. For instance one may extend $\sigma$ to
an automorphism of $\CC$ and use the same argument on the conjugate.

On the tangent line at the identity, multiplication by $\alpha\in\OO$
acts by the scalar $\alpha$, so the conjugate endomorphism acts by
$\sigma(\alpha)$. This specifies which action of the abstract ring
is seen by the uniformizing lattice. Choose an integral ideal
$\mathfrak a$ whose inverse class is that of $J$. Analytically and
hence algebraically,
\[
 E_J\simeq E_{\OO}/E_{\OO}[\mathfrak a],
\]
since enlarging the lattice gives $\mathfrak a^{-1}$. After
conjugation we divide $E_{\OO}^\sigma$ by its subgroup killed by
$\sigma\mathfrak a$. If the source lattice is $D_\sigma$ up to
scaling, the target lattice is $(\sigma\mathfrak a)^{-1}D_\sigma$.
This proves the formula for the curve. Equation \eqref{cm:products}
gives the surface formula. The factor $d_\sigma$ need not be trivial.

For the assertion about fields, take representatives of all the
ideal classes of the fixed order, a finite list. Start with a number
field containing $K$ and all coefficients of the chosen models.
Its finitely many embeddings yield only finitely many conjugate
models. For each of them choose the required identifications.
The group homomorphisms between products of elliptic curves are
matrices of homomorphisms of elliptic curves, each defined over
$\overline\QQ$ by the kernel argument above. This applies also to
the quotient maps with targets as in Lemma~\ref{cm:quotient}.
Adjoin the coefficients needed for these maps and the coordinates
of the torsion points, then take the normal closure. No iteration
is needed. The conjugate of a model depends only on the embedding
of its original field of definition. The isomorphisms and kernel
identities hold over the resulting field by faithful flatness.
\end{proof}

\section{Removing the integer multiplier in the three-class example}
\label{cm:arithmetic}

We specialize to
\[
 K=\QQ(\sqrt{-23}),\qquad
 \omega=(1+\sqrt{-23})/2,\qquad \OO=\ZZ[\omega].
\]
Here $\omega^2-\omega+6=0$. We use two primes to obtain a monic
annihilator and a third to furnish an independent annihilator for
stack localization.

\begin{lemma}\label{cm:class}
The class group of $\OO$ is cyclic of order three. Each prime
$p\in\{2,3,29\}$ splits into nonprincipal ideals. For either
generator $\operatorname{cl}(I)$ there is a choice of prime
$\mathfrak p_{p,+}$ over $p$ with
\[
 \operatorname{cl}(\mathfrak p_{p,+}^{-1})=\operatorname{cl}(I).
\]
The other prime $\mathfrak p_{p,-}$ has inverse class
$\operatorname{cl}(I)^{-1}$.
\end{lemma}

\begin{proof}
The norm of $a+b\omega$ is $(a+b/2)^2+23b^2/4$. Here is the
two-dimensional ideal bound in this case. Let $J$ be a nonzero
integral ideal. Its lattice has covolume $\sqrt{23}\,[\OO:J]/2$.
A disk about zero with squared radius strictly between
$(2/\pi)\sqrt{23}\,[\OO:J]$ and $4[\OO:J]$ contains a nonzero
point $\alpha\in J$. Indeed the disk of half the radius has area
greater than the covolume, so two of its points differ by a nonzero
lattice vector, by projecting to a fundamental domain. Thus
$(\alpha)J^{-1}$ is integral, has class inverse to $J$ and norm
less than four. Every ideal class is represented by an integral
ideal of norm at most three.

Modulo two and three the minimal polynomial of $\omega$ has the
distinct roots $0$ and $1$. In particular
\[
 \mathfrak q_p=(p,\omega),\qquad
 \overline{\mathfrak q}_p=(p,\omega-1)
 \quad (p=2,3)
\]
are distinct prime ideals of norm $p$, with product $(p)$. The norm
formula shows that neither two nor three is represented. The two
primes in $(\omega)=\mathfrak q_2\mathfrak q_3$ represent inverse
classes, so the entire class group is covered by the principal class
and $\operatorname{cl}(\mathfrak q_2)^{\pm1}$. These last two are
distinct since the only elements of norm four are $\pm2$, neither
of which generates $\mathfrak q_2^2$.

Modulo 29 the roots are $11,19$. For an element of norm 29 one
would have $(2a+b)^2=116-23b^2$. The only nonnegative possibilities
on the right are $116,93,24$, none a square. Thus both primes
over 29 also represent the two nontrivial classes.
\end{proof}

For example take $I=\mathfrak q_2$. The choice for the positive
shift is then $\overline{\mathfrak q}_2$ above two and
$\mathfrak q_3$ above three. A consistent choice can therefore use
different roots of the same polynomial modulo the two primes.

\subsection{The cyclic group ring}

For $j$ read modulo three use $E_j=E_{I^j}$ and $A_j=A_{I^j}$.
Choose $F/\QQ$ as in Lemma~\ref{cm:galois} for the three primes
and all three classes. In $R_F$ put
\[
              a_j=[A_j],\qquad c_j=[E_0^3\times E_j].
\]
By \eqref{cm:products} we have $a_i a_j=c_{i+j}$. To encode this
formula introduce
\[
     B=\ZZ[s]/(s^3-1),\qquad
     \mu(s^j)=a_j,\qquad \lambda(s^j)=c_j ,
\]
extending the last two rules by additivity to maps $B\to R_F$.
Then $\mu(u)\mu(v)=\lambda(uv)$ for all $u,v\in B$, by bilinearity.
Neither map needs to be a ring homomorphism. In particular we never
assume that shifting the index of a surface defines an operator
on $R_F$.

Give $A_j$ the action by the $\mathfrak p_{p,\epsilon}$-torsion
for a sign $\epsilon\in\{1,-1\}$. Lemma~\ref{cm:quotient} identifies
all $p+1$ line quotients with $A_{j+\epsilon}$ and the full quotient
with $A_{j+2\epsilon}$. The resulting expression in the torsor
relation of Theorem~\ref{tor:main} is
\begin{align*}
 b_p(A_j)
     &=a_j-(p+1)a_{j+\epsilon}+p a_{j+2\epsilon}\\
     &=\mu\big(s^j B_{p,\epsilon}(s)\big),\\
 B_{p,\epsilon}(s)&=(1-s^\epsilon)(1-p s^\epsilon).
\end{align*}
Thus for $q=3$ or $29$ and every sign pair $(\epsilon,\delta)$,
\begin{equation}\label{cm:mixed}
 P_{2,q}(\LL)\lambda\big(u B_{2,\epsilon}(s)B_{q,\delta}(s)\big)=0
                  \qquad (u\in B).
\end{equation}
Indeed first take $u=s^j$ and use the two actions on $A_j$ and
$A_0$ respectively. The full assertion follows by adding the three
resulting identities with arbitrary integral coefficients. This step
is what allows polynomial combinations of the two quotient operations.

\subsection{Why both directions of a shift help}

For $q=3$, using only positive shifts in \eqref{cm:mixed} would
already give
\[
 182 P_{2,3}(\LL)\lambda\big(u(1-s)^2\big)=0.
\]
In fact multiplying $u$ by the two polynomials $1+ps+ p^2s^2$ for
$p=2,3$ cancels the factors $1-ps$ up to the integer
$(1-2^3)(1-3^3)=182$. Although this integer is prime to three,
nothing permits us to divide it out of the target ring. The
negative shifts remove it integrally.

\begin{lemma}\label{cm:integral}
In $B$ one has
\[
             (B_{p,+},B_{p,-})=(1-s)
                    \quad (p=2,3,29).
\]
\end{lemma}
\begin{proof}
Put $N(s)=1+s+s^2$. In $B/(N(s))$ the two elements
$1-ps$ and $1-ps^{-1}$ have sum $p+2$ and product $1+p+p^2$.
These integers have gcd $\gcd(p+2,3)$ by subtracting
$(p-1)(p+2)$ from the product. For the indicated primes the gcd
is one. Hence a linear combination of the two elements is one
modulo $N(s)$. Lift the coefficients to $B$ and multiply the
identity by $1-s$. The error vanishes because $(1-s)N(s)=0$.
Finally $1-s^{-1}=-s^{-1}(1-s)$ and $-s^{-1}$ is a unit.
This gives the inclusion of $1-s$ in the stated ideal. The reverse
inclusion follows from the same factorization.
\end{proof}

\begin{proposition}\label{cm:ann}
Let $\Delta$ be the additive subgroup of $R_F$ generated by all
$a_i-a_j$. For $q=3,29$,
\[
          P_{2,q}(\LL)\,v w=0 \qquad(v,w\in\Delta).
\]
The subgroup $\Delta$ is Galois stable.
\end{proposition}

\begin{proof}
The kernel of evaluation at $s=1$ in $B$ is $(1-s)B$, and its
image under $\mu$ is exactly $\Delta$. Products therefore belong
to $\lambda((1-s)^2B)$. By Lemma~\ref{cm:integral} the ideal
$(1-s)^2B$ is the sum of the four principal ideals generated by
$B_{2,\epsilon}B_{q,\delta}$. Apply \eqref{cm:mixed} separately to
each summand. For stability, write
$d_\sigma=\operatorname{cl}(I)^{e_\sigma}$ in Lemma~\ref{cm:galois}.
The effect on indices is
\[
                    j\longmapsto 2e_\sigma\pm j,
\]
with sign given by the action on $K$. This permutes the three
surface classes. All isomorphisms used in this statement are
defined over $F$.
\end{proof}

In particular $z=a_0-a_1$ satisfies both annihilation relations
against \emph{every} conjugate $\sigma z$. This is the feature of
the calculation needed for descent. It is stronger than an identity
only for $z^2$.

\section{Additive transfer with elliptic curves that distinguish embeddings}
\label{cm:descent}

The arithmetic step has two requirements. We need to reproduce a
product identity over $\QQ$, and we need to retain enough information
in a sum over embeddings to distinguish one summand later. The first
requires all conjugates as in Proposition~\ref{cm:ann}. For the
second we introduce a different auxiliary curve for each index in
the sequence. These curves will have distinct isogeny classes even
after all conjugations. Their construction is independent of the
choice of quadratic order.

\subsection{The product of two transfers}

Let $F/\QQ$ be finite Galois. For an $F$-variety $X$ write
$\Tr_{F/\QQ}[X]$ for its class with structure morphism composed with
$\Spec F\to\Spec\QQ$. It is a variety over $\QQ$ because the ground
field extension is finite. Closed decompositions are respected,
so this defines an additive homomorphism $R_F\to R_\QQ$. It keeps the
dimension, and preserves smoothness and projectivity of representatives
since $\Spec F\to\Spec\QQ$ is finite \'etale. In particular, it is
different from taking a Weil restriction, which would yield a
product over embeddings after extension to $\CC$.

\begin{lemma}\label{cm:projection}
For $u,v\in R_F$ and $w\in R_\QQ$ one has
\begin{align}
 \Tr_{F/\QQ}(u\, w_F)&=\Tr_{F/\QQ}(u) w,\label{cm:proj}\\
 \Tr_{F/\QQ}(u)\Tr_{F/\QQ}(v)
  &=\Tr_{F/\QQ}\left(u\sum_{\sigma\in\Gal(F/\QQ)}\sigma v\right).
     \label{cm:double}
\end{align}
More generally, given finite extensions $F_1,F_2$ of $\QQ$, write
$F_1\otimes_\QQ F_2=\prod_\alpha L_\alpha$ with field factors
$L_\alpha$. For $u_j\in R_{F_j}$,
\[
 \Tr_{F_1/\QQ}(u_1)\Tr_{F_2/\QQ}(u_2)
   =\sum_\alpha \Tr_{L_\alpha/\QQ}
      \big((u_1)_{L_\alpha}(u_2)_{L_\alpha}\big)
\]
where each base change uses its specified structure homomorphism.
\end{lemma}

\begin{proof}
On generators the first identity is the associativity of fiber
products with one factor defined over $\QQ$. For the general
formula the product over $\QQ$ maps to
$\Spec(F_1\otimes_\QQ F_2)$. Its inverse images over the field factors
are precisely the displayed products and are disjoint open and closed
subschemes. Finally $F\otimes_\QQ F$ has one factor $F$ for each
$\sigma$, with structure maps given by the identity and $\sigma$.
This proves \eqref{cm:double} and the other identities by additivity.
\end{proof}

It follows from \eqref{cm:proj} that one can pass a polynomial
in $\LL$ through a transfer. In \eqref{cm:double} the sum of
conjugates is indispensable. For instance the transfer of the
multiplicative identity is $[\Spec F]$, whose base change to
$\CC$ has $[F:\QQ]$ points.

\subsection{Isolating a single embedding}

\begin{lemma}\label{cm:markers}
Let $F/\QQ$ be any finite Galois extension, with one fixed embedding
in $\CC$. There exist elliptic curves $C_i/F$, $i\ge1$, such that
the complex curves
\[
             C_i^\sigma,\qquad
       (i,\sigma)\in\ZZ_{>0}\times\Gal(F/\QQ),
\]
are non-CM and pairwise nonisogenous. In choosing the curves one
can avoid any prescribed finite set of rational primes as the
primes of nonintegrality of the $j$-invariants.
\end{lemma}

\begin{proof}
We first recall why there are infinitely many rational primes
splitting completely in $F$. This case of the splitting theorem
has an elementary proof. Take an integral primitive element of
$F/\QQ$ with monic minimal polynomial $f\in\ZZ[t]$. Enlarge a
given finite set of primes to include those dividing the
discriminant of $f$. Choose $a$ with $f(a)\ne0$, and let $M$ be
the product of the primes in the enlarged set. The polynomial
\[
              f(a+Mf(a)t)/f(a)
\]
has integral coefficients, is nonconstant and is congruent to $1$
modulo each prime in the set. At some integer argument its absolute
value exceeds one. A prime divisor then gives a root of $f$ modulo
a prime outside the set. This prime has a degree-one place in $F$,
since it avoids the discriminant of the power basis and hence its
index in the full ring of integers. It is unramified. In a Galois
extension all places above this prime have equal residue degrees,
so it splits completely. Repeating gives pairwise distinct primes
$p_i$.

Write $\OO_F$ for the ring of integers and choose one prime
$\mathfrak l_i$ above $p_i$. Select
\[
                j_i\in\mathfrak l_i^{-1}\setminus\OO_F.
\]
Such elements exist since the larger lattice contains $\OO_F$
with index $p_i$. Thus $j_i$ has valuation $-1$ at $\mathfrak l_i$
and is integral at all other finite places. In particular
$j_i\ne0,1728$. For example with $u_i=j_i/(1728-j_i)$ the equation
\[
                        y^2=x^3+3u_i x+2u_i
\]
has nonzero discriminant and invariant $1728u_i/(1+u_i)=j_i$.
Take this model for $C_i$. An elliptic curve with complex multiplication
has integral invariant, so all the resulting curves and their conjugates
are non-CM. The only prime of nonintegrality for $\sigma j_i$ is
$\sigma\mathfrak l_i$. These primes are different for all pairs of
indices since a completely split place has trivial decomposition group.

It remains to show that distinct such primes preclude even a complex
isogeny. Any isogeny over $\CC$ factors into cyclic isogenies of
prime degree by taking a chain in its finite kernel. For a step of
degree $l$ the two invariants satisfy the classical modular equation
$\Phi_l(X,Y)=0$. Its coefficients are integers, and it is monic
in either variable \cite[Theorem 20.17]{cm20},
\cite[Theorems 21.3 and 21.7]{cm21}. In particular every intermediate
invariant is algebraic. Work in a common number field containing them
and $F$. At any finite place of this field, integrality of one
invariant implies integrality of the next by monicity and integral
closedness. The reverse implication holds for the same reason.
Extending a place of $F$ to this field does not change the sign of
a valuation on $F^\times$. Hence the two endpoint invariants must
have the same primes of nonintegrality in $F$, proving the claim.
\end{proof}

The same proof permits countably many finite Galois fields with a
sequence of auxiliary curves for each of them. Enumerate the required
pairs of a field label and a curve index, and at each finite stage
avoid all rational primes used earlier. For two different labels the
chosen rational primes are distinct. After passing to a compositum,
a place over one of them where the first invariant has a pole still
distinguishes the two curves. This also works for distinct labels
attached to the same field.

\subsection{The rational classes}

Return to the three-class example, fix the field of
Lemma~\ref{cm:galois} and use curves as in Lemma~\ref{cm:markers}.
Define
\begin{equation}\label{cm:xy}
 \begin{split}
       z&=a_0-a_1,\qquad P=P_{2,3},\\
       x_i&=\Tr_{F/\QQ}\big(z[C_i]\big),\qquad
       y_i=P(\LL)x_i .
 \end{split}
\end{equation}
Each $x_i$ is a difference of two smooth projective varieties of
dimension three over $\QQ$. The representatives can be disconnected
over $\CC$, even though the two products over $F$ are geometrically
connected. The decomposition over $\CC$ is part of the construction.

\begin{theorem}\label{cm:transfer}
In the unlocalized Grothendieck ring $R_\QQ$ one has
\[
   P_{2,3}(\LL)x_i x_j=P_{2,29}(\LL)x_i x_j=0
                 \qquad (i,j\ge1).
\]
Consequently $y_i x_j=y_i y_j=0$ for all indices. These relations
hold after extension to every characteristic-zero field.
\end{theorem}
\begin{proof}
For $q=3,29$ apply \eqref{cm:double} and \eqref{cm:proj} to obtain
\[
 P_{2,q}(\LL)x_i x_j=
 \sum_{\sigma\in\Gal(F/\QQ)}
 \Tr_{F/\QQ}\big(P_{2,q}(\LL)z(\sigma z)[C_i][C_j^\sigma]\big).
\]
Every summand is zero by Proposition~\ref{cm:ann}. Taking $q=3$
and multiplying once more by $P(\LL)$ as necessary proves the two
remaining relations. The last assertion follows by base change.
\end{proof}

For the additive detection of these classes the relevant formula is
\begin{equation}\label{cm:geometric}
 (x_i)_{\CC}=\sum_{\sigma\in\Gal(F/\QQ)}
       \left([A_0^\sigma\times C_i^\sigma]
                  -[A_1^\sigma\times C_i^\sigma]\right)_{\CC}.
\end{equation}
This follows from the decomposition of $F\otimes_\QQ\CC$ into copies
of $\CC$ indexed by the chosen embedding and its conjugates. The
identity term contains exactly the ideal classes of the original
construction. In every other term the auxiliary elliptic curve is
nonisogenous to $C_i$. This distinction will allow an additive
invariant over $\CC$ to read exactly one summand of the transfer,
without dividing by the degree of the number field.

\section{The integral Hodge structures that distinguish the conjugates}
\label{hd:start}

Fix the embedding $F\hookrightarrow\CC$ used to construct the curves. Here $H^d(X)$ means singular cohomology with integer coefficients modulo torsion, with its integral Hodge structure, for $X$ smooth and projective over $\CC$. Subscripts $\QQ$ mean tensor product with $\QQ$. Our convention for $H(a)$ is that a class of type $(p,q)$ acquires type $(p-a,q-a)$. In particular the second cohomology of a complex elliptic curve is $\ZZ(-1)$. A Hodge lattice is a finite free abelian group with a pure Hodge structure whose rationalization is polarizable. Maps of such lattices are integral linear maps preserving the Hodge decompositions over $\CC$.

The two CM surfaces in $z$ are isogenous. Consequently a computation performed only with rational Hodge structures cannot distinguish the two terms, even after multiplication by the auxiliary curve. We first locate a precise summand rationally, then compute its lattice of integral morphisms. The ideal class of this lattice will give a continuous invariant. For the general background on Hodge structures we use \cite{hdPS,hdV}. All the specific comparisons of Hom spaces needed in the argument will be proved below.

Put
\[
 U=H^1(E_0),\qquad V_i=H^1(C_i),\qquad T_i=U\otimes_{\ZZ} V_i.
\]
The action of $\OO$ on $U$ is by pullback along the complex multiplications of $E_0$. This is a left action because $\OO$ is commutative. Give $T_i$ the action on its first factor. The auxiliary curves of Lemma~\ref{cm:markers} have two roles. Their nonisogeny distinguishes the index and the embedding. Their lack of complex multiplication prevents extra tensors of type $(0,0)$ in the Hom spaces.

\subsection{A calculation in weight one}

For any complex elliptic curves $B_1,B_2$, pullback identifies
\begin{equation}\label{hd:weightone}
 \Hom(B_2,B_1)\ \simeq\
 \Hom_{\mathrm{HS}}\bigl(H^1(B_1),H^1(B_2)\bigr),
\end{equation}
where the left side means homomorphisms of abelian varieties. Indeed the first homology of a complex torus is its period lattice. Dualizing the map on cohomology gives a lattice map from the periods of $B_2$ to those of $B_1$. Preservation of the Hodge decomposition is exactly commutation with the complex structures on the real spans. This follows by separating the holomorphic linear functionals from their conjugates. Thus the map extends to a complex-linear map of the covering complex lines, giving a holomorphic homomorphism. Such a homomorphism is algebraic since the tori are projective, by algebraicity of its graph. Conversely every homomorphism gives these maps, and a map of the covering lines is determined by its effect on periods. Compare the complex-torus description in \cite{hdBL}. Clearing denominators proves the rational version of \eqref{hd:weightone}.

A nonzero morphism between these rational weight-one structures is an isomorphism. This follows either from the isogeny description or from the fact that a rational substructure has equal dimensions in the conjugate types $(1,0)$ and $(0,1)$. In particular, for $V'=H^1(C_j^\sigma)$, where $\sigma\in\Gal(F/\QQ)$, we have
\begin{equation}\label{hd:V}
 \dim_{\QQ}\Hom_{\mathrm{HS}}(V_{i,\QQ},V'_{\QQ})
 =
 \begin{cases}
 1& j=i,\ \sigma=1,\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
For the first case one uses that $\operatorname{End}(C_i)=\ZZ$.

For $U'=H^1(E_\ell^\tau)$ with any $\ell,\tau$ from the construction, $U'_{\QQ}$ is isomorphic to $U_{\QQ}$. Indeed the CM lattices, including their conjugates, are homothetic to fractional ideals of the same imaginary quadratic field, hence commensurable after scaling. The Hodge endomorphisms of $U_{\QQ}$ are exactly $K$, acting by complex multiplication. In particular the underlying vector space of this field, viewed in the internal endomorphism structure, occupies a rational substructure of type $(0,0)$ and dimension two.

\subsection{Separation in a tensor product}

We use $\operatorname{End}_{\QQ}(U_{\QQ})$ for the full vector space of rational linear maps equipped with its weight-zero Hodge structure. Only maps of type $(0,0)$ are Hodge endomorphisms. There is a splitting of rational Hodge structures
\begin{equation}\label{hd:split}
       \operatorname{End}_{\QQ}(U_{\QQ})=K\oplus B ,
\end{equation}
where $B$ has one dimension in each of the types $(1,-1)$ and $(-1,1)$. In fact the full endomorphism space has Hodge numbers $1,2,1$ in the order $(1,-1),(0,0),(-1,1)$. The field exhausts the middle type. One may take the trace-orthogonal complement of $K$, since the trace pairing on $K$ is the nondegenerate field trace pairing. Here $U_{\QQ}$ has dimension one over $K$. Both $B$ and $B^\vee$ are simple as rational Hodge structures, because a nonzero substructure has to contain both conjugate lines.

\begin{lemma}\label{hd:noextra}
There is no nonzero morphism of rational Hodge structures
\[
 B^\vee\longrightarrow V_{i,\QQ}^{\vee}\otimes V'_{\QQ}.
\]
\end{lemma}
\begin{proof}
Such a morphism would be injective. Each of the outer types of the target has dimension one. The image would exhaust both, leaving a rational complementary summand of dimension two entirely of type $(0,0)$. The complement exists since the target is polarizable. More explicitly, the restriction of a polarization to a substructure is nondegenerate by positivity for the associated Hermitian form, and the orthogonal complement is a rational Hodge substructure. There would then be two linearly independent morphisms $V_{i,\QQ}\to V'_{\QQ}$, contrary to \eqref{hd:V}.
\end{proof}

\begin{proposition}\label{hd:factor}
The natural tensor map
\begin{align*}
 &\Hom_{\mathrm{HS}}(U_{\QQ},U'_{\QQ})
       \otimes_{\QQ}\Hom_{\mathrm{HS}}(V_{i,\QQ},V'_{\QQ})\\
 &\hspace{20mm}\longrightarrow
 \Hom_{\mathrm{HS}}(T_{i,\QQ},U'_{\QQ}\otimes V'_{\QQ})
\end{align*}
is an isomorphism. The structures $T_{i,\QQ}$ are pairwise nonisomorphic simple objects of rational dimension four, with endomorphism field $K$.
\end{proposition}
\begin{proof}
Reorder the full internal Hom as
\[
   (U_{\QQ}^\vee\otimes U'_{\QQ})\otimes
   (V_{i,\QQ}^\vee\otimes V'_{\QQ}).
\]
Choose a rational Hodge isomorphism from $U'_{\QQ}$ to $U_{\QQ}$. The first parenthesis then has the splitting \eqref{hd:split}. Rational vectors of type $(0,0)$ from the $B$ summand would give Hodge morphisms as in Lemma~\ref{hd:noextra}. The remaining first factor is a trivial Hodge structure, so taking rational Hodge classes there gives precisely the indicated tensor map. This proves the intrinsic assertion independently of the chosen isomorphism.

On taking identical source and target one gets the endomorphism algebra $K$, since the map sends each endomorphism of the first factor to that endomorphism tensored with the identity. A nontrivial proper substructure of a polarizable rational Hodge structure splits off, so it would give a nontrivial idempotent in this field. Hence the tensor is simple. The assertion for distinct indices follows from \eqref{hd:V}.
\end{proof}

\begin{corollary}\label{hd:small}
There are no rational Hodge morphisms other than zero from $T_{i,\QQ}$ to a sum of Tate lines of weight two or to $H^2(A_\ell^\tau)_{\QQ}$.
\end{corollary}
\begin{proof}
The K\"unneth decomposition for the surface consists of two Tate lines and a tensor of two weight-one CM structures, each rationally isomorphic to $U_{\QQ}$. A polarization identifies $U_{\QQ}$ with $U_{\QQ}^\vee(-1)$. Thus the tensor is isomorphic to the twist by $-1$ of \eqref{hd:split}. Every constituent has dimension at most two. Projection of a nonzero morphism onto some summand would embed a simple object of dimension four into a strictly smaller one.
\end{proof}

\subsection{The integral Hom module}

For a Hodge lattice $H$ of weight two define
\[
       M_i(H)=\Hom_{\mathrm{HS}}(T_i,H).
\]
Make this an $\OO$-module by precomposition. For $\alpha\in\OO$ the action is $f\mapsto f\circ(\alpha\otimes1)$. Define
\[
   d_i(H)=
   \left[\bigwedge_{\OO}^{\rank_{\OO} M_i(H)}M_i(H)\right]
            \ \in\ \Cl(\OO)
\]
in additive notation. For a zero module this is the class of $\OO$, namely zero.

\begin{lemma}\label{hd:add}
These classes are defined for all such $H$, with
\[
 d_i(H\oplus H')=d_i(H)+d_i(H').
\]
Only finitely many $M_i(H)$ are nonzero for fixed $H$.
\end{lemma}
\begin{proof}
The underlying abelian group of $M_i(H)$ is a subgroup of a finite free abelian group. A finite set of generators as abelian group generates also over $\OO$. Every nonzero $\alpha\in\OO$ becomes an automorphism on the rational source, so $\alpha f=0$ forces $f=0$. A finite torsion-free module over the Dedekind ring $\OO$ is projective, and its determinant is an invertible module. The determinant of a direct sum is the tensor product of the two determinants, proving additivity.

A nonzero member of $M_i(H)$ gives an inclusion of $T_{i,\QQ}$ in $H_{\QQ}$. The latter has only finitely many simple constituents since it is polarizable and finite dimensional. Proposition~\ref{hd:factor} shows that distinct indices use distinct constituents.
\end{proof}

The additivity here concerns direct sums. No exactness of an integral Hom functor is needed. Also, taking a determinant over $\ZZ$ would give a free module of rank one and would lose all class group information. The action of the full order on the test object is essential.

\begin{lemma}\label{hd:ideal}
For $U_\ell=H^1(E_\ell)$ there is an isomorphism of $\OO$-modules
\[
                M_i(U_\ell\otimes V_i)\ \simeq\ I^{-\ell}.
\]
For a different index or a different embedding in the auxiliary factor, $M_i(U'\otimes V')$ is zero, even if $U'$ is independently conjugated.
\end{lemma}
\begin{proof}
Proposition~\ref{hd:factor} says that for an identical auxiliary factor all rational Hodge maps in question have the form $f\otimes1_{V_i}$, with $f$ a rational Hodge map from $U_{\QQ}$ to $U_{\ell,\QQ}$. Such a tensor preserves the integral lattices exactly when $f$ does. Indeed choose $v$ from a basis of $V_i$ and a linear functional $v^*$ in its abelian-group dual with $v^*(v)=1$. Applying $f\otimes1$ to $u\otimes v$ and then $1\otimes v^*$ recovers $f(u)$. This argument tests integrality of an already identified Hodge map. It does not require $v$ or $v^*$ to be a Hodge class.

By \eqref{hd:weightone} the integral maps $U\to U_\ell$ are pullbacks of homomorphisms $E_\ell\to E_0$. Their scalars are
\[
         \{c\in\CC:c I^\ell\subset\OO\}= I^{-\ell}.
\]
Indeed the containment puts $c$ in $K$ by testing a nonzero element of $I^\ell$, and the remaining condition is precisely the fractional ideal inverse. Precomposition on cohomology by multiplication by $\alpha$ corresponds to postcomposition on elliptic curves by multiplication by $\alpha$, hence acts by ordinary multiplication on $c$. This accounts for the inverse ideal and fixes the sign of the answer in the class group. The vanishing assertion follows from \eqref{hd:V} and Proposition~\ref{hd:factor} after tensoring with $\QQ$.
\end{proof}

\section{A continuous series with coefficients in an ideal class group}
\label{hd:continuous}

We now extend the preceding construction to a simultaneous test in all cohomological degrees. The method of retaining direct sums in the realization follows Efimov \cite[Section 3]{hdEf}. Compare Ekedahl's extension of cohomological invariants to the dimension completion \cite[Proposition 3.2]{hdEk}. We give the construction because the amount of dimension filtration lost in passing to the invariant determines where the examples first appear. We use the same symbols for classes and their base changes to $\CC$ when the ground field is unambiguous.

Set
\[
      B_0=\bigoplus_{i\ge1}\Cl(\OO),\qquad
      \mathcal B=B_0((t^{-1})).
\]
Thus an element of $\mathcal B$ is a series $\sum_{n\le N}b_nt^n$ with $b_n\in B_0$. Only finitely many indices $i$ occur at each particular power of $t$. There need be no common finite set of indices for all powers. The zero series has degree $-\infty$. The additive topology on $\mathcal B$ has neighborhoods of zero given by series of degree at most $-m$ as $m$ tends to infinity. It is Hausdorff and complete. Indeed a Cauchy sequence stabilizes simultaneously in all exponents above each fixed bound, which gives both an upper bound on the exponents of the limit and its coefficients.

For a class $c\in\Cl(\OO)$ write $\iota_i(c)$ for the vector with $c$ in position $i$ and zero elsewhere. In the case of the order of discriminant $-23$, identify $\Cl(\OO)$ with the additive group of $\FF_3$ by $[I]\mapsto1$ and put $e_i=\iota_i([I])$. The use of a direct sum in $B_0$ will follow from Lemma~\ref{hd:add}.

\begin{theorem}[Simultaneous Hodge invariant]\label{hd:series}
There is a continuous additive map
\[
             \mathcal D:\widehat M_{\CC}\longrightarrow\mathcal B
\]
determined on smooth projective varieties by
\begin{equation}\label{hd:def}
 \mathcal D([X])=
 \sum_{n\in\ZZ}
 \bigl(d_i(H^{2+2n}(X)(n))\bigr)_{i\ge1}\, t^n .
\end{equation}
It satisfies the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $a\ge0$ and $u\in M_{\CC}$,
\[
       \mathcal D(\LL^{-a}u)=t^{-a}\mathcal D(u).
\]
More generally it is linear over $\ZZ((\LL^{-1}))$, acting by evaluation in the completion on the source and by $\LL\mapsto t$ on the target.
\item A class in $F^m M_{\CC}$, or in the closure of its image in the completion, maps to a series of degree at most $-m-2$.
\end{enumerate}
No multiplicative property for arbitrary pairs of motivic classes is asserted.
\end{theorem}

\subsection{The scissor relation and the integral blowup formula}

For each fixed smooth projective $X$, only finitely many cohomology groups enter \eqref{hd:def}. Here cohomology in negative degrees is zero. By Lemma~\ref{hd:add}, every coefficient has finite support, and \eqref{hd:def} initially gives a Laurent polynomial. To see that it respects the relations of the Grothendieck group, use Bittner's presentation \cite[Theorem 3.1]{hdBit}. In characteristic zero it suffices to impose the empty variety relation and
\[
    [\operatorname{Bl}_Z X]-[\mathbb P(N_{Z/X})]=[X]-[Z]
\]
for smooth projective $X$ and smooth closed centers $Z$. One can treat disjoint components separately. A center equal to a whole component contributes only the trivial relation on that component.

Write $c>0$ for the codimension of a center of pure codimension, $\widetilde X=\operatorname{Bl}_Z X$, and $D=\mathbb P(N_{Z/X})$. The decompositions we use are
\begin{align}
 H^q(D)&\simeq\bigoplus_{j=0}^{c-1}H^{q-2j}(Z)(-j),\label{hd:bundle}\\
 H^q(\widetilde X)&\simeq H^q(X)\oplus
       \bigoplus_{j=1}^{c-1}H^{q-2j}(Z)(-j).\label{hd:blow}
\end{align}
We recall why these are integral splittings. In the following argument first keep all torsion in singular cohomology. Write $p:D\to Z$, $j_D:D\to\widetilde X$, $\pi:\widetilde X\to X$ for the structure maps and $\xi=c_1(\mathcal O_D(1))$. The projective bundle theorem gives \eqref{hd:bundle} by pullback and multiplication by $\xi^j$. The map from the right of \eqref{hd:blow} uses $\pi^*$ on the first summand and
\[
               \beta\longmapsto j_{D*}\big(\xi^{j-1}p^*\beta\big)
\]
on the $j$th exceptional summand. Restriction of this last expression to $D$ is $-\xi^j p^*\beta$, by the self-intersection formula for the normal line bundle $\mathcal O_D(-1)$.

For completeness, $\pi^*$ is injective by Poincar\'e duality and the projection formula, since $\pi$ has degree one. Restricting to $D$ separates the exceptional summands from the image of $\pi^*$ by the bundle decomposition. For surjectivity take an arbitrary class on $\widetilde X$. After subtracting exceptional terms its restriction has the form $p^*\gamma$ for a class $\gamma$ on $Z$. The relative cohomology groups for $(X,Z)$ and $(\widetilde X,D)$ are identified by pullback. Indeed the map is a homeomorphism outside the indicated closed sets and induces a homeomorphism on collapsing them to points, by compactness and the Hausdorff property. These pairs are good pairs for relative cohomology by tubular neighborhoods. Naturality of the boundary map shows that $\gamma$ has zero boundary downstairs, so it lifts to $X$. Subtract the pullback of this lift. The remainder comes from relative cohomology upstairs and hence from $X$ by the same identification. This proves the integral formula. An empty center may of course be omitted.

Taking quotients by torsion preserves these direct sums. The maps are pullbacks, multiplication by algebraic classes and a divisor Gysin map, so with the indicated twists they are Hodge morphisms \cite{hdV}. This proves \eqref{hd:bundle} and \eqref{hd:blow} as stated. After twisting by $n$ in degree $2+2n$, all common exceptional terms cancel by direct-sum additivity of $d_i$. The $j=0$ summand in \eqref{hd:bundle} gives the center. This verifies Bittner's relation and defines $\mathcal D$ additively on $R_{\CC}$.

\subsection{The Lefschetz shift}

For smooth projective $X$, the identity
\[
             \LL[X]=[X\times\mathbb P^1]-[X]
\]
and the projective bundle formula leave only the contribution of $H^{2n}(X)(n-1)$ to the coefficient at $t^n$. This is the coefficient of $\mathcal D([X])$ at $t^{n-1}$. Thus $\mathcal D(\LL u)=t\mathcal D(u)$ for every $u\in R_{\CC}$ by generation. Sending $u\LL^{-a}$ to $t^{-a}\mathcal D(u)$ is consequently well-defined even if the map to the localization has a kernel. In detail, equality in the localization gives equality in $R_{\CC}$ after moving to a common denominator and multiplying by some additional power of $\LL$. The corresponding power of $t$ is invertible on the target.

For a smooth projective $X$ this gives the component formula
\begin{equation}\label{hd:component}
 [t^n]\mathcal D([X]\LL^{-a})_i
          =d_i\big(H^{2+2(n+a)}(X)(n+a)\big).
\end{equation}
The equality holds also when the displayed cohomological degree is outside the range of $X$. The value at $n=0$ is a single additive invariant sufficient for many finite combinations. The next coefficient will locate the classes one step more precisely.

\subsection{Dimension estimates and completion}

If $X$ is smooth projective of dimension $d$, the top group $H^{2d}(X)$ is a direct sum of copies of $\ZZ(-d)$ from the components of dimension $d$. Hence the coefficient at $n=d-1$ vanishes by Corollary~\ref{hd:small}. Larger exponents vanish by degree. The dimension bound is therefore
\[
                    \deg\mathcal D([X])\le d-2.
\]
The same bound holds for arbitrary varieties. To prove this, a reduced variety of dimension $d$ can be stratified by integral locally closed affine varieties of dimensions at most $d$. For each integral stratum take a projective closure and resolve it in characteristic zero. A dense open of the stratum agrees with an open in this smooth projective model. The two complements have smaller dimension, so induction gives an expression of the original class as an integral sum of smooth projective classes of dimensions at most $d$. This argument keeps the dimension bound while using the characteristic-zero presentation.

The shift now gives
\[
          \deg\mathcal D([X]\LL^{-a})\le \dim X-a-2.
\]
Consequently $F^m M_{\CC}$ maps to series of degree at most $-m-2$. The map extends uniquely by continuity to the completion, without using separation of the original dimension filtration. The extension has the same estimates since the degree bounds define closed subgroups. Finally a scalar series in $\LL^{-1}$ with finitely many positive powers of $\LL$ is the limit of Laurent polynomials in this topology. Multiplying by a fixed element of the completion is continuous. Taking limits of the Laurent polynomial identities proves the remaining linearity in Theorem~\ref{hd:series}.

\begin{remark}
One can equivalently work with the kernel of the map from the completion to $M_{\CC}/F^m M_{\CC}$ in part (b). This kernel is the closure of the image of $F^m M_{\CC}$. Indeed each deeper coordinate of an element in the kernel is represented by a member of $F^m M_{\CC}$. These representatives approximate the element. No assertion that each $F^m$ is an ideal is involved.
\end{remark}

\section{Evaluation on the transferred threefolds}\label{hd:evaluate}

The preceding construction takes all even cohomological degrees together. For the particular threefolds used in the transfer, there are just two degrees of interest. Their equality after a twist is important since the higher one attains the dimension estimate.

\begin{theorem}\label{hd:main}
For the rational classes $x_j$ of the transfer construction and $y_j=P(\LL)x_j$, after base change to $\CC$ one has
\[
          \mathcal D(x_j)=(1+t)e_j,\qquad
          \mathcal D(y_j)=P(t)(1+t)e_j.
\]
Here $P=P_{2,3}$. In particular $x_j$ has exact virtual dimension three and $y_j$ has exact virtual dimension $146$ in the completed ring, meaning that each belongs to the indicated dimension bound and fails the next smaller bound.
\end{theorem}

\begin{proof}
We use the product of three elliptic curves
\[
                   X_{\ell,j,\sigma}=A_\ell^\sigma\times C_j^\sigma
\]
with $\ell=0,1$. Write $U_1'=H^1(E_0^\sigma)$, $U_2'=H^1(E_\ell^\sigma)$, and $V'=H^1(C_j^\sigma)$. All cohomology of each curve is torsion-free. In the K\"unneth formula the integral cross product is therefore an isomorphism of Hodge lattices, including the following two decompositions.
\begin{align*}
 H^2(X_{\ell,j,\sigma})
   &\simeq \ZZ(-1)^{\oplus 3}\oplus (U_1'\otimes U_2')
       \oplus (U_1'\otimes V')\oplus (U_2'\otimes V'),\\
 H^4(X_{\ell,j,\sigma})(1)
   &\simeq \ZZ(-1)^{\oplus 3}\oplus (U_1'\otimes U_2')
       \oplus (U_1'\otimes V')\oplus (U_2'\otimes V').
\end{align*}
In degree two the three Tate lines come from the degree-two cohomology of a single curve, while each tensor product uses degree zero on the third curve. In degree four the three Tate lines use two factors in degree two. Each tensor product now uses degree two on the remaining curve. The twist removes this latter factor by the integral generator of top cohomology of a complex elliptic curve. In particular there is no division by a polarization degree in this comparison.

In either line the Tate summands and the tensor involving only the two CM curves contribute zero by Corollary~\ref{hd:small}. A rational vanishing implies the corresponding integral vanishing since the groups of morphisms are torsion-free. The other two tensor summands contribute only when $i=j$ and $\sigma=1$ by Lemma~\ref{hd:ideal}. In this case the total module is
\[
                         \OO\oplus I^{-\ell},
\]
of determinant class $-\ell[I]$. Degrees zero and six, when twisted to weight two, consist of Tate classes and have zero contribution. For clarity the calculation at the chosen index and embedding gives
\[
\begin{array}{c|cccc}
  &t^{-1}&t^0&t^1&t^2\\ \hline
 X_{0,i,1}&0&0&0&0\\
 X_{1,i,1}&0&-[I]&-[I]&0
\end{array}
\]
in the $i$th component. For the entry with $\ell=0$, both surviving summands are present but free over $\OO$.

Under our embedding, transfer to $\QQ$ followed by base change to $\CC$ gives
\[
        x_j=\sum_{\sigma\in\Gal(F/\QQ)}
               \bigl([X_{0,j,\sigma}]-[X_{1,j,\sigma}]\bigr)
                \quad\text{in }R_{\CC}.
\]
Indeed $F\otimes_{\QQ}\CC$ is a product of copies of $\CC$, indexed by the embeddings. Each marked embedding occurs once. It is crucial here that the factor $C_j$ was attached over $F$ before applying transfer. Otherwise several differences of ideal classes could appear in the same component. The displayed table gives $\mathcal D(x_j)=(1+t)e_j$. The identity for $y_j$ follows from Theorem~\ref{hd:series}(a).

Each $x_j$ has dimension at most three by construction, and its series has degree one. The estimate in Theorem~\ref{hd:series}(b) excludes dimension at most two. Since $P$ is monic of degree $143$, $y_j$ has dimension at most $146$ and its series has degree $144$, which excludes dimension at most $145$.
\end{proof}

\subsection{Reading arbitrary Laurent coefficients}

Define the normalized additive map
\[
   \mathcal R(u)=\big(P(t)(1+t)\big)^{-1}\mathcal D(u).
\]
The inverse here is a scalar series with integer coefficients. Indeed a monic polynomial of degree $d$ is $t^d$ times a polynomial in $t^{-1}$ with constant term one. This gives an inverse in $\ZZ((t^{-1}))$ and therefore an action on $\mathcal B$. In particular no vector of ideal classes is being divided by its order.

\begin{corollary}\label{hd:read}
Suppose the integers $a_{jn}$ have a uniform upper bound $N$ on their exponents $n$, and for each $n$ only finitely many $j$ have $a_{jn}\ne0$. Then
\[
 \mathcal R\left(\sum_{n\le N}\sum_j a_{jn}\LL^n y_j\right)
       =\sum_{n\le N}\left(\sum_j a_{jn}e_j\right)t^n.
\]
In particular if some $a_{jn}$ is prime to three, the motivic series is nonzero and is not divisible by three in $\widehat M_{\CC}$. If this happens already in degree $N$, its virtual dimension is exactly $146+N$.
\end{corollary}
\begin{proof}
The motivic series converges since the terms grouped by exponent have virtual dimensions bounded above by $146+n$, independently of the indices present. For each truncation the identity follows by scalar linearity. Passing to the limit gives the displayed formula. The target is killed by three and its coordinate functions detect each coefficient modulo three. If the top coefficient is nonzero in this target, the unnormalized series has degree $144+N$ and the dimension assertion follows from Theorem~\ref{hd:series}.
\end{proof}

The proviso about the top coefficient is intentional. When a leading coefficient is a nonzero multiple of three, its image in the class group vanishes. The invariant alone does not tell whether that leading motivic coefficient vanishes. The coefficient test in the corollary still works at all smaller exponents, regardless of the fate of the larger terms.

\subsection{Changing the order and the field of definition}

\begin{proposition}\label{hd:general}
Let $K$ be any imaginary quadratic field with maximal order $\OO$, and take $E_0=\CC/\OO$. For each $j$ let $I_j$ be an invertible fractional ideal and use $E_{I_j}=\CC/I_j$. Use any finite Galois fields $F_j/\QQ$ with embeddings into $\CC$ over which the corresponding models are defined. Suppose that $C_j/F_j$ are non-CM elliptic curves whose conjugates indexed by all pairs $(j,\sigma)$, $\sigma:F_j\hookrightarrow\CC$, are pairwise nonisogenous. Define
\[
 w_j=\Tr_{F_j/\QQ}\Big(
     \big([E_0\times E_0]-[E_0\times E_{I_j}]\big)[C_j]\Big).
\]
Then the simultaneous test constructed using this $K$ and the chosen auxiliary curves gives
\[
               \mathcal D(w_j)=(1+t)\iota_j([I_j]).
\]
The transfer in each term uses its own field $F_j$.
\end{proposition}
\begin{proof}
The rational calculation used only the two conjugate nontrivial Hodge types in the complement of the imaginary quadratic field in $\operatorname{End}_{\QQ}(U_{\QQ})$. This holds for every imaginary quadratic field. The module argument uses that $\OO$ is Dedekind. In Lemma~\ref{hd:ideal} replace $I^\ell$ by $I_j$. The resulting fractional ideal is $I_j^{-1}$ and subtracting the second surface changes the sign. Conjugating any of the CM factors still gives an elliptic curve with the same CM order up to isomorphism. Finally the nonisogeny hypothesis on the auxiliary curves gives \eqref{hd:V} with $\sigma$ ranging over the embeddings of the particular $F_j$. Thus each transfer calculation takes place over its own field, and the K\"unneth calculation compares all terms over $\CC$. There is no extension of all transfers to a compositum, which could repeat embeddings and introduce unwanted integer factors.
\end{proof}

\section{A family with unbounded detector orders}\label{sec:growth}

The preceding construction distinguishes arbitrarily many classes with one fixed ideal class group. Detection in a finite group leaves a question about rational coefficients. We now vary the quadratic field. The main requirement is compatibility of the product relations between \emph{different} fields. We will use one fixed prime in the first position of every product and a prime depending only on the second position. This asymmetric choice lets us put a single polynomial on each member of the family before taking a sum.

We use three classical facts from algebraic number theory
\cite{neu,cox,cheb}. Minkowski's bound for a quadratic imaginary field of discriminant $-d$ gives an integral ideal of norm at most $2\sqrt d/\pi$ in each class. The Artin map identifies the ideal class group with the Galois group of the Hilbert class field over the quadratic field. Finally Chebotarev's theorem supplies prime ideals with prescribed Frobenius in a finite abelian extension. We use arithmetic Frobenius on roots of unity, and use the Artin map with this same convention. We give the disjointness and size arguments because the congruence on the second prime will control the order that remains visible.

\subsection{Large orders using one small split prime}

\begin{lemma}\label{gr:order}
Let $r$ run through primes congruent to $7$ modulo $8$, and set
\[
 K_r=\QQ(\sqrt{-r}),\qquad
 \OO_r=\ZZ[(1+\sqrt{-r})/2].
\]
The prime $2$ splits. If $\mathfrak p$ lies above $2$ and $n$ is the order of $\operatorname{cl}(\mathfrak p)$, then
\[
                        2^n\ge r/4,\qquad n<r .
\]
In particular $n$ tends to infinity and is relatively prime to $r$.
\end{lemma}
\begin{proof}
The discriminant is $-r$. The minimal polynomial of the displayed generator is $X^2-X+(r+1)/4$, with two distinct roots modulo two. If $\mathfrak p^n=(\alpha)$, then $\alpha$ is integral of norm $2^n$. It cannot be a rational integer since the two primes over $2$ occur with different valuations. Write $\alpha=(a+b\sqrt{-r})/2$ with $b\ne0$. Its norm is $(a^2+rb^2)/4$, giving the first bound.

For the second, write $B=\lfloor 2\sqrt r/\pi\rfloor$. The number of ideals of norm $m$ is at most the number of positive divisors of $m$. Indeed a split prime with exponent $e$ allows $e+1$ distributions, and the other primes allow at most one. By Minkowski's bound the class number is therefore at most
\[
             \sum_{m=1}^{B} m=\frac{B(B+1)}2\le B^2<r .
\]
The order divides the class number. Infinitely many primes in this progression exist by Dirichlet's theorem, or by Chebotarev in the eighth cyclotomic field.
\end{proof}

\begin{lemma}\label{gr:prime}
For each such $r$ with $n>2$, there are infinitely many rational primes $q\ne 2,r$ split in $K_r$ with a prime $\mathfrak q$ over $q$ satisfying
\[
    \operatorname{cl}(\mathfrak q)=\operatorname{cl}(\mathfrak p),
    \qquad q\equiv -1\pmod n .
\]
\end{lemma}
\begin{proof}
Let $H$ be the Hilbert class field of $K_r$. It is Galois over $\QQ$ since the conjugate field is again the maximal unramified abelian extension of $K_r$. Only $r$ can ramify at finite primes in $H/\QQ$. The cyclotomic field $\QQ(\zeta_n)$ is unramified outside primes dividing $n$. Their intersection is thus unramified at every finite prime of $\QQ$. Minkowski's discriminant bound implies that a number field other than $\QQ$ has absolute discriminant greater than one. Hence the intersection is $\QQ$. Both extensions are Galois, so the restriction map gives
\[
 \Gal(H(\zeta_n)/K_r)
    \simeq\Gal(H/K_r)\times(\ZZ/n\ZZ)^\times.
\]
Choose the element with first coordinate the Artin image of $\operatorname{cl}(\mathfrak p)$ and second coordinate $-1$. Chebotarev gives a positive density of prime ideals of $K_r$ with this Frobenius. Those of residue degree two have density zero, since their norms are squares of rational primes. Discard these and the finitely many primes over $2rn$. The remaining ideals have rational prime norm $q$ and are split over $\QQ$. Their Frobenius on $\zeta_n$ raises it to the $q$th power, proving both requirements.
\end{proof}

The primes thus obtained have divergent reciprocal sum. Indeed the positive Dirichlet density of the prime ideals gives divergence as the real parameter tends to one. Discarding the degree-two primes costs a convergent sum and each rational prime occurs at most twice. Thus the set is eligible for Theorem~\ref{sep:main}.

\begin{lemma}\label{gr:odd}
The class number of $K_r$ is odd.
\end{lemma}
\begin{proof}
Conjugation acts by inversion on the class group, since a fractional ideal times its conjugate is rational principal. If a class is fixed, represent it by $J$ with $\overline J=xJ$. Applying conjugation twice gives $x\bar x=1$ since this positive rational number is a unit. Write $x=b/\bar b$, taking $b=1+x$ unless $x=-1$, when we take $b=\sqrt{-r}$. Now $bJ$ is fixed by conjugation. Split primes in its factorization occur in conjugate pairs to equal powers, inert primes are principal, and the unique ramified prime is generated by $\sqrt{-r}$. Consequently $bJ$ is principal. There is no element of order two in the finite class group.
\end{proof}

\subsection{All shifts from a single rational prime}

Let $n>1$ be odd and put $B_n=\ZZ[s]/(s^n-1)$ and $N_n=1+\cdots+s^{n-1}$. For any prime $p$ with $\gcd(n,p-1)=1$, we have
\begin{equation}\label{gr:ideal}
  \big((1-s)(1-ps),(1-s^{-1})(1-ps^{-1})\big)=(1-s)
                             \quad\text{in } B_n .
\end{equation}
In the quotient by $N_n,1-ps,1-ps^{-1}$ one has $s=p=s^{-1}$. Thus $s^2=s^n=1$, forcing $p=s=1$ in that ring. Now $N_n=n$ is zero there, and the coprimality hypothesis makes the quotient zero. Express one in the ideal of those three generators and multiply by $1-s$. The term with $N_n$ vanishes and $1-s^{-1}$ differs from $1-s$ by a unit. This proves \eqref{gr:ideal} integrally. The point of the Frobenius condition in Lemma~\ref{gr:prime} is that this coprimality holds both for $p=2$ and for any of the selected $q$, however composite the odd order $n$ may be.

Choose a strictly increasing sequence $r_j$ of primes as in Lemma~\ref{gr:order} with $n_j>2$. Use subscripts $j$ for the associated fields and ideals. For each $j$ take two distinct primes $q_j,q'_j$ in Lemma~\ref{gr:prime} giving a pair of polynomials as in Theorem~\ref{sep:main} for $p=2$. Put $I_j=\mathfrak p_j^{-1}$. The inverse classes of the chosen primes over $q_j,q'_j$ are both $[I_j]$. Here brackets on ideals denote ideal classes.

Fix $j$ temporarily and suppress its subscript. Over a finite Galois extension $F/\QQ$ as in Lemma~\ref{cm:galois}, take the surfaces
\[
                  A_a=E_{\OO}\times E_{I^a},
               \qquad a\in\ZZ/n\ZZ .
\]
Take the finite list of torsion data for $2,q,q'$ simultaneously. Let $\mu$ be the additive map from $B_n$ to $R_F$ taking $s^a$ to $[A_a]$. For $p=2,q,q'$ each of the two primes above $p$ yields one of the two quotient formulas
\[
         b_p(A_a)=\mu\big(s^a(1-s^\epsilon)(1-ps^\epsilon)\big),
                       \qquad\epsilon\in\{1,-1\}
\]
by Lemma~\ref{cm:quotient}. We specify the acting subgroup by the choice of $\epsilon$. Equation \eqref{gr:ideal}, expanded in the additive basis of $B_n$, expresses
\[
                        z=[A_0]-[A_1]
\]
as an integral linear combination of $b_p(A_a)$ for each of the three $p$ separately. This assertion makes no use of multiplication in the target of $\mu$.

Choose a single auxiliary curve $C/F$ by Lemma~\ref{cm:markers}. Use its defining property for all embeddings of this one field. Define, with the subscript restored,
\[
     u_j=\Tr_{F_j/\QQ}(z_j[C_j']),\qquad
     v_j=P_{2,q_j}(\LL)u_j\quad\text{in }R_{\QQ}.
\]
We use $C_j'$ to distinguish these curves from the family of markers for the fixed order of discriminant $-23$. No nonisogeny assumption across different $j$ is needed here.

\begin{theorem}\label{gr:cross}
For all indices $i,j$, including $i=j$, one has
\[
    P_{2,q_j}(\LL)u_i u_j=0,\qquad v_i v_j=0
                            \quad\text{in }R_{\QQ}.
\]
Every $u_j$ has virtual dimension at most three. Their images in the stack ring, hence in the dimension completion, annihilate one another over every characteristic-zero field.
\end{theorem}
\begin{proof}
Decompose the finite \'etale $\QQ$-algebra $F_i\otimes_{\QQ}F_j$ into its field factors $B$. The product $u_i u_j$ is the sum of the additive transfers from $B$ of the corresponding products after extension by the two embeddings into $B$. This follows for varieties by their fiber product over $\QQ$ and then by additivity.

On each factor use the expression in terms of $b_2$ for $z_i$ and the expression in terms of $b_{q_j}$ for $z_j$. All quotient descriptions base change along the embeddings, including the specified actions of the constant groups. We thus have a linear combination of products of $b_2$ with $b_{q_j}$, multiplied by the two curve classes. Theorem~\ref{tor:main} annihilates this by $P_{2,q_j}(\LL)$. The multiplier commutes with transfer by the projection formula, proving the first equality. Multiplying also by $P_{2,q_i}(\LL)$ proves the second.

Each term before applying the polynomial is a product of three curves viewed over the smaller field by a finite morphism of bases. This gives the dimension bound. The same argument with $q'_j$ shows $P_{2,q'_j}(\LL)u_i u_j=0$. The two multipliers generate the unit ideal in the stack ring by our choice of the primes. This proves the last assertion.
\end{proof}

\subsection{Separating the quadratic fields}

For each $j$ take the single-coordinate version of Theorem~\ref{hd:series} with quadratic field $K_j$, CM curve $E_{\OO_j}$ and marker $C_j'$. Write the resulting map as
\[
 \Delta_j:\widehat M_{\CC}\longrightarrow
                 \Cl(\OO_j)((t^{-1})).
\]
Throughout the paper $B((t^{-1}))$ for an abelian group $B$ means series with coefficients in $B$ and exponents bounded above. This is a module over $\ZZ((t^{-1}))$. Denote by $T_j'$ the associated weight-two integral Hodge structure. The calculation of Section~\ref{hd:start} gives a simple rational Hodge structure $(T_j')_{\QQ}$ with endomorphism field $K_j$.

\begin{theorem}\label{gr:signals}
After extension to $\CC$ the following identities hold.
\[
       \Delta_j(u_i)=
       \begin{cases}
           (1+t)c_j& i=j,\\
           0&i\ne j ,
       \end{cases}
 \qquad c_j=[I_j].
\]
The order of $c_j$ is $m_j=n_j$, which tends to infinity. For every single $w\in M_{\CC}$ only finitely many $\Delta_j(w)$ are nonzero.
\end{theorem}
\begin{proof}
The rational structures $(T_j')_{\QQ}$ are pairwise nonisomorphic since their endomorphism fields have distinct discriminants. For one fixed $i$, examine the products of three elliptic curves in $u_i$ after extension to $\CC$. In degree two their rational simple factors of dimension four can come only from a mixed pair of one CM curve and the marker. The CM pair contributes only constituents of dimensions at most two. Each mixed pair is simple with endomorphism field $K_i$, also for the conjugate varieties, by the same weight-one calculation. In degree four with a twist by one the identical list occurs, since each mixed pair now has the top cohomology of the remaining elliptic curve as spectator. Degrees zero and six contribute only Tate structures. This proves the off-diagonal assertion.

For $i=j$ the nonidentity embeddings contribute zero by separation of the marker. For the identity embedding, the two CM factors of $A_e$ yield the module $\OO_j\oplus I_j^{-e}$ in each of the two contributing degrees. Its class is $-e[I_j]$. Taking the difference for $e=0,1$ proves the formula. The order is $n_j$ by construction.

Finally a smooth projective variety has only finitely many even cohomology groups. After the specified twists their rationalizations have finite length. A nonzero integral Hom module requires a nonzero rational map from the corresponding simple structure. Only finitely many of our pairwise nonisomorphic simple objects can occur. Generation by smooth projective classes and the shift rule for $\LL$ prove the assertion on $M_{\CC}$.
\end{proof}

We stress that the numbers $m_j$ are orders of the \emph{detected values}. A nonzero multiple of $u_j$ could have zero value and still be nonzero. We use no upper bound on additive orders in a Grothendieck ring.

\section{Changing the ground field}\label{sec:descent}

Our invariants are over $\CC$. Extension of scalars to $\CC$ need not be available for $k$ itself. Moreover there may be elements on the other side of an asserted relation which did not come from $\QQ$. We explain which data must descend simultaneously. The argument will apply to divisibility in the completion and also to the larger subring $\Alg_k$.

\subsection{Finite witnesses to dimension bounds}

\begin{lemma}\label{ds:finite}
Let $k_0\subset k$ be fields of characteristic zero and let $w\in M_{k_0}$. If $w_k\in F^m M_k$, then there is a subfield $k_1$ of $k$ finitely generated over $k_0$ such that $w_{k_1}\in F^m M_{k_1}$. A finite list of elements of $M_k$ can also be defined over a common such field, with a chosen expression for each of them.
\end{lemma}
\begin{proof}
Write a membership as an equality
\[
                  w_k=\sum_{\nu=1}^s b_\nu[X_\nu]\LL^{-a_\nu},
       \qquad \dim X_\nu-a_\nu\le -m .
\]
All coefficients are integers and $a_\nu\ge0$. After clearing denominators, equality in the localization means that multiplication by a further power of $\LL$ gives equality in $R_k$. This extra power is necessary because $\LL$ can be a zero divisor. Equality in $R_k$ is witnessed by a finite integral linear combination of scissor relations in the free group on varieties, together with identifications by isomorphisms. Choose all varieties, closed subvarieties and their complements occurring in this witness, and the isomorphisms and their inverses.

All these data have finite presentation. They descend over a field generated by finitely many coefficients, as do the identities for the morphisms. One can see this by using finite affine covers, finite presentations on the charts and finite gluing data on covers of their intersections. Alternatively apply the limit results of \cite[Limits of Schemes]{stacks}. After extension to $k$ the schemes are reduced and separated, hence these properties hold on the models by faithfully flat descent. Dimensions of finite type schemes over fields are unchanged under field extension. This proves the same membership over the chosen field. The assertion for a finite list without relations follows from the same argument on representatives.
\end{proof}

\begin{lemma}[Countable witnesses]\label{ds:count}
A countable list of elements of $\widehat M_k$ together with countably many polynomial equalities among them and specified scalars from $\Scal$ can be lifted to the completion over a single countably generated subfield $k_0\subset k$ over $\QQ$. In this statement a class already specified by a convergent series over $\QQ$ can be retained with that presentation. Elements in $\Alg_k$ can be retained with specified finite expressions using scalars and classes of varieties.
\end{lemma}
\begin{proof}
For each element take one representative $w_m\in M_k$ of each coordinate for $m\ge1$. The conditions
\[
                         w_{m+1}-w_m\in F^mM_k
\]
are countably many statements covered by Lemma~\ref{ds:finite}. Take a countable union of the finite data of definition, adjoining all finite witnesses. The representatives therefore define elements of a completion over a countably generated field. Representatives for a prescribed element from $\widehat M_{\QQ}$ may be taken over $\QQ$ from the start. For the finite expressions for $\Alg_k$ use Lemma~\ref{fil:scalar}, or simply expand the inverses of $\LL^n-1$ as series in $\LL^{-1}$. Thus we may include the finitely many variety classes for each such expression as additional data.

At this stage all the required polynomial expressions exist in the smaller completion. For each purported equality there take the difference and choose representatives of all its coordinates in the smaller localized ring. Their images in $M_k$ belong to the corresponding filtration groups since the equality holds over $k$. Enlarge the field again by the finitely many coefficients for each such membership. The two sides now agree in every coordinate. The enlargement remains countably generated and preserves the previous data. This reasoning only uses additive coordinate projections. Products are formed in the completion before taking their coordinates.
\end{proof}

Every countably generated field of characteristic zero embeds into $\CC$ over $\QQ$, by choosing images for a transcendence basis and extending through the algebraic extension. Thus if any of the specified equalities held over $k$, they would hold simultaneously over $\CC$, with the given rational classes unchanged. In particular we can descend a putative divisor of an element by $3$ even if this divisor is a genuinely infinite motivic sum.

\subsection{The finite examples over all fields}

\begin{proof}[Proof of Theorem~\ref{main:finite}]
Use the classes of Theorem~\ref{cm:transfer}. Their representatives have the stated dimension since the structural maps from the finite separable field are finite \'etale. The product identities in $R_{\QQ}$ are those of that theorem. Each $x_ix_j$ is killed by both $P_{2,3}(\LL)$ and $P_{2,29}(\LL)$. Theorem~\ref{tor:bez} in the stack localization therefore gives $x_ix_j=0$ there. All these identities base change.

If an integral combination with a coefficient prime to three were divisible by three in $\widehat M_k$, Lemma~\ref{ds:count} would give the same divisibility over $\CC$. For the $x_i$, Theorem~\ref{hd:main} sends the combination to $(1+t)\sum_i a_i e_i$, which is nonzero in a group of exponent three. For the $y_i$ the value has the additional monic factor $P(t)$, a unit on the target. These contradictions prove the assertion in the completion. Divisibility in any of the earlier rings would imply divisibility there. Taking a single $y_i$ proves nonreducedness throughout.
\end{proof}

\begin{corollary}\label{ds:series}
Let $a_{in}$ be integers with finitely many nonzero entries for each exponent $n$ and exponents bounded above by $N$. Then
\[
                   \sum_{n\le N}\sum_i a_{in}\LL^n y_i
\]
converges in $\widehat M_k$. If any coefficient is prime to three the value is nonzero modulo three. If a coefficient at $N$ is prime to three its virtual dimension is exactly $N+146$. The corresponding assertions for $x_i$ hold with $N+3$.
\end{corollary}
\begin{proof}
The upper bounds follow from the geometric expressions. An improvement in the upper bound descends by Lemma~\ref{ds:finite} applied to the representative at the single relevant coordinate. Divisibility descends by Lemma~\ref{ds:count}. Over $\CC$ the two assertions follow from Corollary~\ref{hd:read} and its proof with the monic factor omitted for $x_i$.
\end{proof}

\section{A square-zero ideal beyond the Laurent span of stacks}\label{sec:large}

Write $u_j$ for the transferred threefold combinations of Section~\ref{sec:growth}. They have virtual dimension at most three and all products vanish in the completion. We first separate a single completed sum from finite expressions in stack classes. Then we separate many sums at once.

\begin{lemma}\label{lg:finite}
For $w\in\Alg_{\CC}$ the subset of $j$ with $\Delta_j(w)\ne0$ is finite.
\end{lemma}
\begin{proof}
By Lemma~\ref{fil:scalar} write $w$ as a finite sum of scalars times elements of $M_{\CC}$. Each of those elements has finite support among the tests by Theorem~\ref{gr:signals}. Each scalar multiplies the value of each test by the same formal series, so this list of indices cannot enlarge.
\end{proof}

There is no corresponding bound for arbitrary elements of $\widehat M_{\CC}$. For any subset $B$ of the positive integers the element
\begin{equation}\label{lg:sum}
                    Z_B=\sum_{j\in B}\LL^{-j}u_j
                         \quad\text{in }\widehat M_{\QQ}
\end{equation}
is defined, since the virtual dimensions are at most $3-j$. The product of two such sums is zero, either by multiplying partial sums or by continuity of multiplication and Theorem~\ref{gr:cross}. For every $j$ we have the exact identity
\begin{equation}\label{lg:value}
          \Delta_j((Z_B)_{\CC})=
          \begin{cases}
             t^{-j}(1+t)c_j & j\in B,\\
             0 & j\notin B .
          \end{cases}
\end{equation}
This follows by continuity even though $\Delta_j$ is only additive and scalar linear. In particular no value of a product of two arbitrary motives has been inferred by multiplying their invariants.

\begin{proposition}\label{lg:single}
For infinite $B$ and any nonzero $f\in\Scal$, one has $f Z_B\notin\Alg_k$ after extension to $k$.
\end{proposition}
\begin{proof}
Over $\CC$ write $a$ for the leading coefficient of $f$. The highest potential coefficient in $f(t)t^{-j}(1+t)c_j$ is $a c_j$. For all sufficiently large $j$, $m_j>|a|$ by Theorem~\ref{gr:signals}. Thus this coefficient is nonzero for those $j\in B$. Lemma~\ref{lg:finite} gives the contradiction. If a finite expression existed over $k$, Lemma~\ref{ds:count} would give one over $\CC$.
\end{proof}

To give a single explicit element of infinite order one can take $B$ to be all positive integers. For example, to rule out annihilation by any specified integer $a\ne0$, it suffices over $\CC$ to choose an index with $n_j>2|a|$ and read the coefficient of $t^{1-j}$ in that test. This nonvanishing can be certified at a finite precision depending on $a$. There is no fixed bound on the precision used by this proof as $|a|$ grows.

\begin{proof}[Proof of Theorem~\ref{main:large}]
Label the finite nonempty binary strings injectively by positive integers, for example by writing a leading $1$ followed by the string in binary. For each infinite binary sequence $\alpha$ let $B_\alpha$ be the set of labels of its nonempty finite initial segments. Each set is infinite and any two distinct ones have finite intersection. Set $Z_\alpha=Z_{B_\alpha}$.

Consider a finite relation
\begin{equation}\label{lg:rel}
                   \sum_{\alpha\in A} f_\alpha Z_\alpha\in\Alg_k,
                     \qquad f_\alpha\in\Scal.
\end{equation}
As in Proposition~\ref{lg:single} we can pass to $\CC$ if such a relation exists. Fix $\beta\in A$ with $f_\beta\ne0$. Remove from $B_\beta$ its intersections with all the other sets indexed by $A$. This removes only finitely many indices. On the remaining infinite set equation \eqref{lg:value} gives the same test values as for $f_\beta Z_\beta$ alone. Infinitely many are nonzero by the leading coefficient argument. This contradicts Lemma~\ref{lg:finite}.

The ideal generated by the $Z_\alpha$ is square-zero by commutativity, distributivity and the pairwise product formula. The proved independence modulo $\Alg_k$ implies independence in the ring. Restricting coefficients to integers gives an injection of a direct sum of $2^{\aleph_0}$ copies of $\ZZ$ into the ideal. Localization at the nonzero integers preserves this injection and all the zero products. This proves the last assertion.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.91cm,y=.87cm,>=Stealth,
 dot/.style={draw=ink,fill=white,circle,inner sep=1.8pt},
 selected/.style={circle,fill=sea,inner sep=2.4pt}]
\foreach \x in {0,...,7}{\draw[ink!45] (\x,0)--({2*floor(\x/2)+.5},1);}
\foreach \x in {0,...,3}{\draw[ink!45] ({2*\x+.5},1)--({4*floor(\x/2)+1.5},2);}
\draw[ink!45] (1.5,2)--(3.5,3)--(5.5,2);
\draw[sea,very thick] (3.5,3)--(1.5,2)--(.5,1)--(1,0)--(.8,-.5);
\draw[sea,very thick,dashed] (1.5,2)--(2.5,1)--(2,0)--(2.2,-.5);
\foreach \x in {0,...,7}{\node[dot] at (\x,0) {};}
\foreach \x in {0,...,3}{\node[dot] at ({2*\x+.5},1) {};}
\node[dot] at (5.5,2) {};
\foreach \x/\y in {3.5/3,1.5/2,.5/1,2.5/1,1/0,2/0}{\node[selected] at (\x,\y) {};}
\node[anchor=west,font=\small] at (8,2) {common prefix};
\node[anchor=west,font=\small] at (8,1) {distinct indices};
\node[anchor=west,font=\small] at (8,0) {separate tests};
\end{tikzpicture}
\caption{Each vertex below the root indexes a different imaginary quadratic field. Two paths share only a finite initial list of tests. After discarding that list each path has witnesses of unbounded order.}
\end{figure}

\subsection{Two further consequences}

\begin{corollary}\label{lg:size}
For countable $k$ the additive group of $\widehat M_k$ has cardinality $2^{\aleph_0}$ and its rationalization has dimension $2^{\aleph_0}$. The same cardinality and rational dimension hold for the square-zero ideal of Theorem~\ref{main:large}.
\end{corollary}
\begin{proof}
Varieties of finite type over a countable field have countably many isomorphism classes, by finite presentations and finite gluing data. Thus $M_k$ and its individual additive quotients are countable. Their countable product has cardinality at most $2^{\aleph_0}$. Tensoring an abelian group of this cardinality with the rationals cannot increase its cardinality. The lower bounds follow from the free subgroup in Theorem~\ref{main:large}.
\end{proof}

\begin{corollary}\label{lg:near}
Every neighborhood of zero in $\widehat M_k$ contains square-zero elements of infinite order outside $\Alg_k$. The closure of the ideal generated by the $u_j$ is square-zero and contains the free module of Theorem~\ref{main:large}.
\end{corollary}
\begin{proof}
Take infinite $B$ contained arbitrarily far out in the positive integers in \eqref{lg:sum}. This gives the first statement by Proposition~\ref{lg:single}. The ideal generated by the $u_j$ has all products zero. Continuity of multiplication and the Hausdorff property give the same conclusion on its closure. That closure contains every series \eqref{lg:sum} by taking partial sums and is an ideal by continuity of multiplication by each fixed element.
\end{proof}

\section{Simultaneous survival for every odd modulus}\label{sec:odd}

The unbounded-order proof used only the growth of a sequence of positive integers. This does not guarantee detection modulo a specified prime. We now arrange that a \emph{single} sequence gives independence modulo every odd integer. We use one additional input on class groups of imaginary quadratic fields. This section is independent of the proof of Theorem~\ref{main:large}, except for the general methods developed there.

For an odd integer $m>1$ put
\[
   \Scal_m=(\ZZ/m\ZZ)((t^{-1})),\qquad
   B_{k,m}=\widehat M_k/(\Alg_k+m\widehat M_k).
\]
Thus $B_{k,m}$ is a module over $\Scal_m$ since each coefficient series modulo $m$ lifts to an integral series and the kernel of scalar reduction is $m\Scal$. We use only the ordinary additive multiple $m\widehat M_k$, without taking a closure.

\begin{theorem}\label{odd:theorem}
There are sequences $\xi_i,\eta_i\in R_{\QQ}$ and elements $W_\alpha\in\widehat M_{\QQ}$ indexed by the infinite binary sequences, independent of the choice of $m$, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The $\xi_i$ are differences of smooth projective threefold classes. Their pairwise products vanish in the stack ring. Each $\eta_i$ is a monic polynomial in $\LL$ times $\xi_i$, and $\eta_i\eta_j=0$ in $R_{\QQ}$ for all $i,j$.
\item For every odd $m>1$ a tail of each sequence separately is free over $\ZZ/m\ZZ$ after reduction modulo $m$, in each of $R_k,M_k,\Stk_k,\widehat M_k$ for every characteristic-zero $k$. More precisely, the images of the tail form a basis of the submodule they generate.
\item The $W_\alpha$ have pairwise zero products in $\widehat M_k$. Their images in $B_{k,m}$ are linearly independent over $\Scal_m$ for every odd $m>1$. They are also linearly independent over $\Scal$ in $\widehat M_k/\Alg_k$.
\end{enumerate}
\end{theorem}

In particular a single nonzero integral square-zero class in the completion can remain nonzero modulo all odd integers greater than one. More strongly, after reduction modulo any such integer, the completion contains a square-zero ideal carrying a free module of rank $2^{\aleph_0}$ over $\Scal_m$. The statement about $B_{k,m}$ locates these classes outside the scalar span of all finite stack expressions even after reduction.

\subsection{Choosing primitive classes}

\begin{lemma}\label{odd:fields}
Given an odd $d>1$, there are infinitely many imaginary quadratic fields $K$ of discriminant prime to $d$ such that the class group of the maximal order has an element $a$ of odd order $n$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The integer $d$ divides $n$, and $n$ has the same prime divisors as $d$.
\item There is a homomorphism $\pi:\Cl(\OO_K)\to\ZZ/d\ZZ$ with $\pi(a)=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Beckwith's class group theorem \cite[Theorem 1.1]{beck} with its parameters
\[
               g=2d,\qquad B=8d,\qquad A=8d-1.
\]
Here $g\equiv2\pmod4$, so the extra condition for $g$ divisible by four is unnecessary, and $\gcd(A,B)=1$. The theorem supplies infinitely many square-free positive $D\equiv A\pmod B$ with an element of order $2d$ in the imaginary quadratic class group for $-D$. In particular $D\equiv7\pmod8$, so $-D$ is a fundamental discriminant, and $\gcd(D,d)=1$. Distinct such $D$ give distinct fields.

For each prime $\ell$ dividing $d$, choose a cyclic direct summand of maximal order $\ell^{a_\ell}$ in the $\ell$-primary part of the class group. The existence of an element of order $2d$ implies $a_\ell\ge v_\ell(d)$. Choose a generator in each of these summands and add the generators in the direct sum, with all other coordinates zero. The resulting element $a$ has order $\prod_{\ell\mid d}\ell^{a_\ell}$. Project to the chosen summands, send the chosen generators to $1$ modulo $\ell^{v_\ell(d)}$, and use the Chinese remainder theorem. This gives $\pi$.
\end{proof}

The second step in this proof is important. An element of exact order $d$ can be a multiple of a prime dividing $d$ in a larger group. Its value need not survive reduction. A generator in a largest cyclic factor provides the required homomorphism.

\subsection{An alternative supply of the required orders}

Here is a second proof of the arithmetic input, avoiding an asymptotic count of quadratic fields. It uses the classical family with radicand $1-4p^d$ of Gross and Rohrlich \cite[Theorem 5.3]{gr}, also discussed in \cite[Section 4]{hoque}. Compare the related family with radicand $p^2-2q^n$ in \cite{ch}. We include the elementary calculation for the particular primes needed here because we need an element of given order, rather than just divisibility of a class number, and because control of ramification enters the subsequent choice of Frobenius.

Fix an odd integer $d>1$ and a finite set of odd primes containing the factors of $d$. Take a prime $p>d$ congruent to $-1$ modulo three and to $1$ modulo every prime in the set other than three. Such primes exist by the Chinese remainder theorem and Dirichlet's theorem. Put
\[
      D=4p^d-1,\qquad K=\QQ(\sqrt{-D}),\qquad
      \gamma=(1+\sqrt{-D})/2.
\]
The integer $D$ is prime to the prescribed primes. Modulo three it is $-5$, and modulo each other specified prime it is $3$. Since $D\equiv3\pmod4$, its square-free part has the same residue modulo four. Thus $K$ has odd discriminant, avoids the specified primes and is neither $\QQ(\sqrt{-1})$ nor $\QQ(\sqrt{-3})$. Its only units are $\pm1$. This construction gives infinitely many distinct fields by adjoining all prime divisors of earlier discriminants to the excluded set at each stage.

The algebraic integer $\gamma$ has trace $1$ and norm $p^d$. Its ideal and the conjugate ideal are coprime since $\gamma+\bar\gamma=1$. Thus $p$ splits and $(\gamma)=\mathfrak b^d$ for a prime above $p$. Suppose the class of $\mathfrak b$ had order strictly less than $d$. For some prime $\ell\mid d$ the ideal $\mathfrak b^{d/\ell}$ would then be principal, generated by $\beta$. The sign of $\beta$ can be chosen so that $\gamma=\beta^\ell$, as $\ell$ is odd. Write $u$ for the trace of $\beta$ and $v=p^{d/\ell}$ for its norm.

The traces $S_j=\beta^j+\bar\beta^j$ satisfy
\[
        S_0=2,\qquad S_1=u,\qquad
        S_j=u S_{j-1}-v S_{j-2}\quad(j\ge2).
\]
For odd $j$ every term of this polynomial contains $u$. Hence $S_\ell=1$ forces $u=\pm1$. Reduction modulo $p$ gives $1\equiv u^\ell\pmod p$, so $u=1$ since $p$ is odd. With this value, $S_2=1-2v$ and the recurrence gives $S_j\equiv1-jv\pmod{v^2}$ for every $j\ge2$. Thus $v\mid\ell$, impossible since $v\ge p>d$. The class of $\mathfrak b$ has exact order $d$. Passing to maximal cyclic summands as in Lemma~\ref{odd:fields} proves the required statement, including its primitivity condition.

This second proof can be used in all that follows. The quantitative theorem of Beckwith additionally permits a square-free parameter in a fixed progression, while the elementary construction places no square-freeness requirement on $D$.

\subsection{Primes in a chosen class}
\begin{lemma}\label{odd:primes}
For the data of Lemma~\ref{odd:fields} the rational primes $p$ which split in $K$, have a prime above them of inverse class $a$, and satisfy $p\equiv-1\pmod n$ have divergent reciprocal sum.
\end{lemma}
\begin{proof}
The discriminant is prime to $n$. As in Lemma~\ref{gr:prime}, the Hilbert class field and $\QQ(\zeta_n)$ have disjoint finite ramification, so have trivial intersection. Prescribe the Artin image of $-a$ in the class field factor, in additive class group notation, and $-1$ in the cyclotomic factor. The positive-density degree-one argument there gives the assertion.
\end{proof}

\subsection{A finite list of primes at each stage}

Set $d_j=\prod_{b=1}^j(2b+1)$. Choose pairwise distinct fields and data $K_j,a_j,n_j,\pi_j$ by Lemma~\ref{odd:fields} for $d=d_j$. Each fixed odd $m>1$ divides $d_j$ for all sufficiently large $j$. In what follows the symbol $a_j$ refers to an ideal class. Denote the prime set of Lemma~\ref{odd:primes} by $\mathcal Q_j$.

Choose $p_j\in\mathcal Q_j$. For each $i\le j$ choose two primes $q_{ij},q'_{ij}$ from $\mathcal Q_j$ different from $p_i$ so that
\[
               P_{p_i,q_{ij}},\quad P_{p_i,q'_{ij}}
\]
satisfy Theorem~\ref{sep:main}. This is possible by deleting $p_i$ from $\mathcal Q_j$ and applying that theorem. At stage $j$ the resulting list consists of at most $1+2j$ rational primes. No later step will require any new data over the field of definition chosen at this stage.

For $K_j$ take an ideal $I_j$ in the class $a_j$. Form the surfaces indexed by the powers of $I_j$ over a common finite Galois extension $F_j/\QQ$ supporting the quotients at the entire list of primes, in both orientations. Every prime $p$ in this list satisfies $\gcd(n_j,p-1)=1$, since $p\equiv-1\pmod{n_j}$ and $n_j$ is odd. Therefore \eqref{gr:ideal} expresses the difference
\[
            z_j=[E_{\OO_j}^2]-[E_{\OO_j}\times E_{I_j}]
\]
by integral sums of $b_p$ for \emph{each} prime in the list. With a marker curve $C_j''$ chosen for $F_j$ set
\[
 \xi_j=\Tr_{F_j/\QQ}(z_j[C_j'']),\qquad
 Q_j(t)=\prod_{i=1}^j P_{p_i,q_{ij}}(t),\qquad
 \eta_j=Q_j(\LL)\xi_j .
\]

For $i\le j$ present $z_i$ using $p_i$ and $z_j$ using $q_{ij}$ or $q'_{ij}$. Lemma~\ref{cm:projection} applied to the two transfers and Theorem~\ref{tor:main} give
\[
       P_{p_i,q_{ij}}(\LL)\xi_i\xi_j
          =P_{p_i,q'_{ij}}(\LL)\xi_i\xi_j=0
                    \quad\text{in }R_{\QQ}.
\]
The two annihilators give $\xi_i\xi_j=0$ in $\Stk_{\QQ}$. Already in $R_{\QQ}$ the factor built into $Q_j$ gives $\xi_i\eta_j=0$. By symmetry $\eta_i\eta_j=0$ without an ordering condition. This proves part (a). The finite product in $Q_j$ may grow in degree. We only sum the classes $\xi_j$ in the completion, so that no increasing dimension bound is needed.

\subsection{Uniform reduction}

Let $\Delta_j'$ be the test for this new field and marker. As in Theorem~\ref{gr:signals}, over $\CC$ it gives zero on $\xi_i$ for $i\ne j$ and $(1+t)a_j$ on $\xi_j$. It vanishes on any fixed member of $\Alg_{\CC}$ for all but finitely many indices. For $m\mid d_j$ apply $\pi_j$ coefficientwise and reduce modulo $m$. This gives an additive test
\[
               \delta_{j,m}:\widehat M_{\CC}\longrightarrow\Scal_m
\]
that is linear for the scalar action via reduction. In particular it vanishes on $m\widehat M_{\CC}$. It takes $\xi_j$ to $1+t$ and $\eta_j$ to $(1+t)Q_j(t)$, both units in $\Scal_m$ by monicity. This holds for composite $m$ as well. Applying the tests separately proves (b) over $\CC$. Lemma~\ref{ds:count} passes a putative divisibility to $\CC$ and hence proves (b) over $k$.

Use the same sets $B_\alpha$ as in the proof of Theorem~\ref{main:large} and let
\[
                     W_\alpha=\sum_{j\in B_\alpha}\LL^{-j}\xi_j .
\]
These series converge, with pairwise zero products. If an integral scalar combination $\sum_{\alpha\in A} f_\alpha W_\alpha$ for a finite set $A$ belonged to $\Alg_k+m\widehat M_k$, the equality with a sum of elements of the indicated groups would pass to $\CC$ by Lemma~\ref{ds:count}. Fix $\beta\in A$. Choose $j\in B_\beta$ sufficiently large that $m\mid d_j$, that $j$ lies in none of the other sets under consideration, and that the test at $j$ vanishes on the chosen term of $\Alg_{\CC}$. Applying $\delta_{j,m}$ gives
\[
                       t^{-j}(1+t)\overline f_\beta=0 .
\]
Thus $\overline f_\beta=0$ in $\Scal_m$. All scalar combinations over $\Scal_m$ can be lifted coefficient by coefficient, proving the independence modulo $m$. An integral scalar relation modulo $\Alg_k$ would reduce to such a relation for every odd $m$. Each integer coefficient divisible by every odd $m$ is zero. This proves (c) and completes the proof of Theorem~\ref{odd:theorem}.

The proof does not treat the modulus two. In the present argument the class is chosen in a cyclic group of odd order and its two orientations give \eqref{gr:ideal}. For even order the implication from $s^2=s^n=1$ to $s=1$ fails. Also every odd prime $p$ has $p-1$ even. Thus the two-prime procedure cannot simply be repeated with the same coprimality conditions.

\section{Leading classes and the scope of the conclusions}\label{sec:end}

The examples admit a description at one graded level of the dimension filtration. In particular, their nonvanishing does not depend on looking at all filtration depths at once. For an increasing dimension filtration $G_d$, use the convention
\[
               \operatorname{gr}_d G=G_d/G_{d-1}.
\]
We take $G_d R_k$ generated by varieties of dimension at most $d$, and $G_d M_k=F^{-d}M_k$. On $\widehat M_k$ use $\widehat F^{-d}$. Multiplication induces graded rings. The map on associated graded groups from $M_k$ to $\widehat M_k$ is an isomorphism. Indeed each coordinate in $M_k/F^m M_k$ is attained by a constant sequence, and the kernel of that projection from the completion is $\widehat F^m$.

\begin{proposition}\label{end:graded}
The leading classes of the $y_i$ in $\operatorname{gr}_{146}R_k$ are linearly independent after reduction modulo three, with all pairwise products zero. In $\operatorname{gr}_0 M_k$ the images of
\[
                         \LL^{-146}y_i,\qquad \LL^{-3}x_i
\]
agree for each $i$ and have the same independence and product properties. The image of $\operatorname{gr}_{146}R_k$ in $\operatorname{gr}_{146}M_k$ thus already contains infinitely many independent classes modulo three.
\end{proposition}
\begin{proof}
Suppose a finite linear combination $\sum_i a_i y_i$ belonged to $3G_{146}M_k+G_{145}M_k$. Descend a witness to a finitely generated field, retaining its two dimension bounds, by Lemma~\ref{ds:finite}. Over $\CC$ the coefficient of $t^{144}$ of the simultaneous invariant on the first summand is zero because its target has exponent three. On the second summand it is zero by the dimension estimate. The coefficient for the indicated combination is $\sum_i a_i e_i$ since $P(t)(1+t)$ is monic of degree $144$. Hence every $a_i$ is divisible by three. Any such relation in the graded group of $R_k$ would imply the one we just tested by functoriality.

All products of the $y_i$ already vanish before taking leading classes. Multiplication by $\LL^{-146}$ identifies the relevant graded group of $M_k$ with degree zero. The equality asserted there follows on expanding
\[
              \LL^{-146}y_i
            = \LL^{-3}x_i+
                \LL^{-3}\big(\LL^{-143}P(\LL)-1\big)x_i .
\]
The correction has virtual dimension at most $-1$.
\end{proof}

\begin{corollary}\label{end:odd}
For each odd $m>1$, $\operatorname{gr}_0 M_k$ modulo $m$ contains a square-zero ideal with a free submodule of countably infinite rank over $\ZZ/m\ZZ$.
\end{corollary}
\begin{proof}
Take $\LL^{-3}\xi_j$ for the tail in Theorem~\ref{odd:theorem}. Their products vanish in the completion, hence in its associated graded ring and therefore in that of $M_k$. At degree zero the coefficient of $t^{-2}$ of $\delta_{j,m}$ reads $1$ on the $j$th class and $0$ on all other members of the family. It vanishes on virtual dimension at most $-1$. As in Proposition~\ref{end:graded}, a relation over $k$ would descend and contradict the coefficient test. The ideal generated by these classes has square zero.
\end{proof}

\subsection{Which arrows preserve the examples?}

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}l X X@{}}
\toprule
Ring & Classes with zero products & Test for survival\\
\midrule
$R_k$ & $y_i$ and, separately, $\eta_i$ & Integral realization after passage to the completion\\
\addlinespace
$M_k$ & The same polynomial multiples & The leading coefficient detects their exact dimension\\
\addlinespace
$\Stk_k$ & The unweighted $x_i$ and, separately, $\xi_i$ & Two annihilators generate the unit ideal, and the completion detects nonvanishing\\
\addlinespace
$\widehat M_k$ & The sums $Z_\alpha$ or $W_\alpha$ & Infinitely many distinct finite tests outside every finite scalar span\\
\addlinespace
$\widehat M_k\otimes\QQ$ & The same sums after scalar extension & No nonzero integer kills a nontrivial finite integral combination\\
\bottomrule
\end{tabularx}
\end{center}

There are two distinct uses of the leading coefficient. For finite examples a single coefficient can witness survival at the top possible dimension. For the rationalized completion, given a proposed integer annihilator one chooses an index whose test has sufficiently large order. The index then specifies a coefficient of the completed invariant. This is a family of finite obstructions to one equality in the completion.

The equations give units as well. For any square-zero ideal $J$ in a commutative ring the map $a\mapsto1+a$ carries its additive group isomorphically to the subgroup $1+J$ of units, with inverse on elements given by subtracting $1$. Hence the completed rings considered here have groups of units containing free abelian subgroups of rank $2^{\aleph_0}$ arising from square-zero elements. No logarithm, division or choice of topology on the unit group is needed.

\subsection{Open distinctions}

We end by making explicit what remains undecided by these arguments. First, one can ask about the quaternionic difference in \cite[Question 12.1]{ganz} itself. The detector here requires projective modules over a commutative maximal order and extracts the class of a determinant line. An ideal class of a definite quaternion order is different data. The product and detection arguments here do not decide that difference.

Second, the examples of infinite additive order are produced in the completion. For an individual finite $x_i$ or $y_i$ the class group calculation is silent about multiples divisible by three. Even the simultaneous result for odd moduli uses a tail depending on the modulus. It gives no assertion that $R_k\otimes\QQ$, $M_k\otimes\QQ$ or $\Stk_k\otimes\QQ$ is nonreduced. It would be interesting to find finite square-zero examples with infinite additive order surviving in $M_k$. Third, the effect on our infinite sums of the map in \eqref{eq:twoQ} remains to be determined. The finite detector orders cannot be discarded before the inverse limit in the proof given here.

\paragraph{Verification and authorship disclosure.}
The polynomial certificate in Section~\ref{tor:extras} uses exact integer and finite-field arithmetic. The factorization and the Euclidean remainder data were checked independently. AI tools assisted with mathematical development, literature review, drafting and informal checks. The text was primarily AI-generated. No formal proof verification is claimed.
\begingroup\small\raggedright\endgroup

\begin{thebibliography}{99}
\bibitem{asy} T.~Annala, M.~Satriano and E.~Sundbo. Grothendieck ring of varieties and at-the-characteristic numerical invariants. \arx{2610.02690}.

\bibitem{torBD}
A.~Bartel and T.~Dokchitser.
Brauer relations in finite groups.
\arx{1103.2047}.

\bibitem{beck} O.~Beckwith. Class number divisibility for imaginary quadratic fields. \arx{1809.05750}.

\bibitem{torBergh}
D.~Bergh.
The binomial theorem and motivic classes of universal quasi-split tori.
\arx{1409.5410}.

\bibitem{hdBL} C.~Birkenhake and H.~Lange. \emph{Complex Abelian Varieties}. Second edition, Grundlehren der mathematischen Wissenschaften 302, Springer, 2004.

\bibitem{hdBit} F.~Bittner. The universal Euler characteristic for varieties of characteristic zero. \emph{Compos. Math.} 140 (2004), 1011--1032. \arx{math/0111062}.

\bibitem{bor} L.~Borisov. Class of the affine line is a zero divisor in the Grothendieck ring. \arx{1412.6194}.

\bibitem{ch} K.~Chakraborty and A.~Hoque. Exponents of class groups of certain imaginary quadratic fields. \arx{1801.00392}.

\bibitem{torConlon}
S.~B.~Conlon.
Monomial representations under integral similarity.
\emph{J. Algebra} 13 (1969), 496--508.

\bibitem{cox} D.~A.~Cox. \emph{Primes of the Form $x^2+ny^2$}. Second edition, Wiley, 2013.

\bibitem{dl} J.~Denef and F.~Loeser. Germs of arcs on singular algebraic varieties and motivic integration. \arx{math/9803039}.

\bibitem{hdEf} A.~I.~Efimov. Some remarks on $\mathbb L$-equivalence of algebraic varieties. \arx{1707.08997}.

\bibitem{hdEk} T.~Ekedahl. The Grothendieck group of algebraic stacks. \arx{0903.3143}.

\bibitem{ganz} D.~Ganz. The Grothendieck ring of varieties is not reduced in characteristic zero. \href{https://hexagonmath.org/2612.01162v1}{Hexagon 2612.01162v1} (2026).

\bibitem{gr} B.~H.~Gross and D.~E.~Rohrlich. Some results on the Mordell-Weil group of the Jacobian of the Fermat curve. \emph{Invent. Math.} 44 (1978), 201--224.

\bibitem{hoque} A.~Hoque. On the exponents of class groups of some families of imaginary quadratic fields. \arx{2005.12512}.

\bibitem{cmKani} E.~Kani. Products of CM elliptic curves. \emph{Collect. Math.} 62 (2011), 297--339. \href{https://www.queensu.ca/academia/kani/sites/acadkaniwww/files/uploaded_files/Papers/CMprod3.pdf}{Author's version}.

\bibitem{lar} M.~Larsen and V.~A.~Lunts. Motivic measures and stable birational geometry. \arx{math/0110255}.

\bibitem{cheb} H.~Lenstra. \href{https://websites.math.leidenuniv.nl/algebra/Lenstra-Chebotarev.pdf}{The Chebotarev density theorem}. Lecture notes, Leiden University.

\bibitem{loo} E.~Looijenga. Motivic measures. \arx{math/0006220}.

\bibitem{neu} J.~Neukirch. \emph{Algebraic Number Theory}. Grundlehren der mathematischen Wissenschaften 322, Springer, 1999.

\bibitem{hdPS} C.~A.~M.~Peters and J.~H.~M.~Steenbrink. \emph{Mixed Hodge Structures}. Ergebnisse der Mathematik und ihrer Grenzgebiete, third series, 52, Springer, 2008.

\bibitem{poonen} B.~Poonen. The Grothendieck ring of varieties is not a domain. \arx{math/0204306}.

\bibitem{torRok}
K.~R\"okaeus.
The computation of the classes of some tori in the Grothendieck ring of varieties.
\arx{0708.4396}.

\bibitem{cmRosen} J.~Rosen and A.~Shnidman. Extensions of CM elliptic curves and orbit counting on the projective line. \arx{1608.01390}.

\bibitem{ss} M.~Satriano and E.~Sundbo. $K$-equivalence and integral cohomology. \arx{2601.22085}.

\bibitem{torScott}
L.~L.~Scott.
Integral equivalence of permutation representations.
In \emph{Group Theory} (Granville, OH, 1992), World Scientific, 1993, 262--274.

\bibitem{stacks} The Stacks Project Authors. \href{https://stacks.math.columbia.edu/tag/01YT}{Limits of Schemes}. The Stacks Project.

\bibitem{cm18} A.~V.~Sutherland. \href{https://math.mit.edu/classes/18.783/2019/LectureNotes18.pdf}{Lecture 18}. Elliptic Curves, MIT 18.783, Spring 2019.

\bibitem{cm20} A.~V.~Sutherland. \href{https://math.mit.edu/classes/18.783/2019/LectureNotes20.pdf}{Lecture 20}. Elliptic Curves, MIT 18.783, Spring 2019.

\bibitem{cm21} A.~V.~Sutherland. \href{https://math.mit.edu/classes/18.783/2019/LectureNotes21.pdf}{Lecture 21}. Elliptic Curves, MIT 18.783, Spring 2019.

\bibitem{hdV} C.~Voisin. \emph{Hodge Theory and Complex Algebraic Geometry I}. Cambridge Studies in Advanced Mathematics 76, Cambridge University Press, 2002.
\end{thebibliography}
\end{document}